\documentclass[11pt]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage{amssymb,amsmath,amsthm,mathtools}
\usepackage{longtable,booktabs}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{textcomp}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The Nagata--Higman nilpotency index for n = 5 is 15},pdfauthor={Michael Amor Righi},pdfsubject={Computer-assisted proof that N(5)=15},pdfkeywords={Nagata-Higman theorem, nil algebras, Kuzmin conjecture, computer-assisted proof}}
\usepackage{enumitem}
\usepackage{array}
\newcolumntype{Q}[1]{>{\raggedright\arraybackslash}p{#1}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{mainthm}{Main Theorem}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\Fp}{\mathbb{F}_p}
\newcommand{\Fpb}{\overline{\mathbb{F}}_p}
\newcommand{\HW}{\mathrm{HW}}
\newcommand{\SYT}{\mathrm{SYT}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\spn}{\operatorname{span}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\kk}{\Bbbk}
\newif\ifUnconditional\Unconditionaltrue
\newcommand{\stAself}{done (328/328)}
\newcommand{\stArank}{done (328/328)}
\newcommand{\stArecon}{done: K-LOW independent evaluator, checks C0--C5 on 328/328 shapes (46793 witness rows), 0 failures}
\newcommand{\stBself}{done (135/135)}
\newcommand{\stBrank}{done (135/135)}
\newcommand{\stBrecon}{done: K-LOW, C0--C5 on 135/135 shapes (42444 witness rows), 0 failures}
\newcommand{\stCself}{done (176/176)}
\newcommand{\stCrank}{done (176/176)}
\newcommand{\stCrecon}{done twice: K-LOW 176/176; independent evaluator of the audit 176/176; 169/169 matrices identical entry by entry}
\newcommand{\stDself}{done (328/328)}
\newcommand{\stDrank}{done (328/328)}
\newcommand{\stDrecon}{not performed (hardened verifier: input validation only)}
\newcommand{\stEself}{done (135/135)}
\newcommand{\stErank}{done (135/135)}
\newcommand{\stErecon}{not performed (hardened verifier: input validation only)}
\newcommand{\stFself}{done (176/176)}
\newcommand{\stFrank}{done (176/176)}
\newcommand{\stFrecon}{not performed (hardened verifier: input validation only)}
\newcommand{\stGself}{done (176/176 and 176/176 full; self-checks)}
\newcommand{\stGrank}{none (rank witness from the same eliminator)}
\newcommand{\stGrecon}{n/a}
\newcommand{\stHself}{done (109/109 full)}
\newcommand{\stHrank}{partial (pivot certificates re-checked on 4 small cases)}
\newcommand{\stHrecon}{independent checker code (own relations and pairing): 81/109}
\newcommand{\stAcover}{done}
\newcommand{\stBcover}{done}
\newcommand{\stCcover}{done}
\newcommand{\stDcover}{done}
\newcommand{\stEcover}{done}
\newcommand{\stFcover}{done}
\newcommand{\stGcover}{n/a}
\newcommand{\stHcover}{n/a}
\newcommand{\stAalt}{regressions; 150 shapes vs direct (deg 8--11)}
\newcommand{\stBalt}{$d_\mu$ = production on 134/135}
\newcommand{\stCalt}{production 176/176; $D_\lambda$ equal on 174/176}
\newcommand{\stDalt}{dims equal to 65521}
\newcommand{\stEalt}{dims equal to 65521}
\newcommand{\stFalt}{same $D_\lambda$ as 65521}
\newcommand{\stGalt}{2nd route (direct children): 158 $\lambda$}
\newcommand{\stHalt}{98/109 at $\ge2$ primes}
\newcommand{\stAindep}{done (K-LOW chain: all 463 shapes and 176/176 certificates)}
\newcommand{\stBindep}{done (K-LOW chain: all 463 shapes and 176/176 certificates)}
\newcommand{\stCindep}{done (K-LOW chain: all 463 shapes and 176/176 certificates)}
\newcommand{\stDindep}{not performed}
\newcommand{\stEindep}{not performed}
\newcommand{\stFindep}{not performed}
\newcommand{\stGindep}{n/a}
\newcommand{\stHindep}{n/a}

\newcommand{\NcertB}{176}

\newcommand{\NcertokA}{176}
\newcommand{\NcertokB}{176}
\newcommand{\NverAlow}{328}
\newcommand{\NverBlow}{328}

\newcommand{\NverAfourteen}{135}
\newcommand{\NverBfourteen}{135}
\newcommand{\StatAfourteen}{complete}
\newcommand{\StatBfourteen}{complete}

\newcommand{\StatKaudit}{complete: no defect found (AUDIT-ARITH.md, AUDIT-EVAL.md)}
\newcommand{\NspotA}{97}
\newcommand{\NtwoPrimes}{98}
\newcommand{\NdirChildren}{158}
\newcommand{\NKCHK}{81}
\newcommand{\StatKlow}{complete}
\newcommand{\NklowShapes}{463}
\newcommand{\NklowRows}{89237}
\newcommand{\NklowCerts}{176}

\newcommand{\NklowBareiss}{169}
\newcommand{\NklowMinors}{446}
\newcommand{\NklowMinorsOk}{446}
\newcommand{\NklowBsame}{169}
\newcommand{\NklowBfiles}{169}
\newcommand{\NklowCtrl}{23/23}
\newcommand{\NklowLitEight}{2444}
\newcommand{\NieCerts}{176}
\newcommand{\StatCompare}{complete: 169/169 non-empty certificates compared, 309211 entries, 0 mismatches; C-engine determinants equal to the stored values for 169/169}
\newcommand{\StatHard}{PASS}
\newcommand{\NhardShapes}{463}
\newcommand{\NhardCerts}{176}
\newcommand{\StatHardVal}{PASS at both primes}
\newcommand{\NhardTests}{63}
\newcommand{\NhardTestsTot}{63}
\newcommand{\StatCoverA}{complete}
\newcommand{\StatCoverB}{complete}
\newcommand{\StatIndepA}{complete}
\newcommand{\StatIndepB}{not performed}
\newcommand{\StatKlaud}{complete: no soundness defect; bounds proved}
\newif\ifAetoe\Aetoetrue
\newif\ifBetoe\Betoetrue
\newif\ifKlow\Klowtrue
\newif\ifCompare\Comparetrue
\newif\ifKlaud\Klaudtrue
\newif\ifAfourteen\Afourteentrue

\newcommand{\WorkingTitle}{The Nagata--Higman nilpotency index for $n=5$ is $15$}
\title[The Nagata--Higman index for $n=5$]{\WorkingTitle}
\author{Michael Amor Righi}
\thanks{ORCID 0009-0006-3170-9540.}
\date{Version 4, 6 December 2026.}

\begin{document}

\begin{abstract}
Let $N(n)$ be the least $N$ such that every associative algebra over a field of characteristic $0$ satisfying $x^n=0$ satisfies $x_1x_2\cdots x_N=0$. Kuzmin proved $N(n)\ge n(n+1)/2$ and conjectured equality. The conjecture was known for $n\le 4$; for $n=5$ the best published bounds were $15\le N(5)\le 21$. We give a computer-assisted proof that $N(5)=15$; how its computations were verified is stated below.

We reduce the statement to the vanishing of $176$ multiplicities $m_\lambda$, $\lambda\vdash 15$, in the multilinear component of the relatively free algebra. Each $m_\lambda$ is a corank of an integer matrix whose columns are indexed by standard polytabloids; there are up to $292{,}864$ columns. We prove a ``Pieri lift'' theorem (Theorem~\ref{thm:L}): a full-rank test on a space of dimension $D_\lambda\le 120$, built from degree-$14$ data, certifies $m_\lambda=0$. Iterating it from degree $8$ upward, every linear-algebra step has at most a few thousand columns.

We report the computational checks in six verification categories (Section~\ref{sec:levels}): producer self-check; separate exact rank check; independent relation reconstruction; complete-chain coverage; independent complete-chain verification; alternative discovery reproduction. At the prime $p=65521$, \emph{independent complete-chain verification} is reported (\StatIndepA): a second row evaluator, written from the definitions without reading or calling the original engine, checked the sufficient conditions of Lemma~\ref{lem:suff} on all \NklowShapes{} stored kernels of degrees $8$--$14$ and rebuilt all $176$ degree-$15$ certificates; the original engine with a separate verifier also covers the whole chain (\StatCoverA). At the prime $p=65519$, only complete-chain coverage by the original engine is reported (\StatCoverB); no independent reconstruction was done at that prime. Either of the two complete chains at $65521$ suffices for the conclusion (Section~\ref{sec:trust}). Alternative pipelines reproduced the result at two further primes, and direct full-rank computations confirm the $109$ partitions in the hook class $k\le3$. The result is a computer-assisted proof whose trusted base is stated in Section~\ref{sec:trust}; it has not been formally verified and has not been reviewed by a human expert.
\end{abstract}

\maketitle

\noindent\textbf{Status.} Preprint prepared with substantial AI assistance (drafting, code and computations; see the statement at the end); it has not been reviewed by a human expert. Citations whose theorem or section numbers could not be checked against the source are marked as such, in the text and in the bibliography. Every verification-status statement in this paper is generated from the computation logs (Section~\ref{sec:levels}); a verification category not shown complete by a log is reported as \emph{pending}. Section~\ref{sec:limitations} lists the open items.

\tableofcontents

\section{Introduction}\label{sec:intro}

Let $K$ be a field of characteristic $0$, and let $\mathrm{Nil}_n$ be the variety of associative, not necessarily unital, $K$-algebras satisfying $x^n=0$. By the Dubnov--Ivanov--Nagata--Higman theorem \cite{DI43,Na52,Hi56}, every algebra in $\mathrm{Nil}_n$ is nilpotent, of index at most $2^n-1$. Let $N(n)$ denote the least such index (the \emph{Nagata--Higman index}). Razmyslov proved $N(n)\le n^2$ \cite{Ra74}. Kuzmin proved $N(n)\ge n(n+1)/2$ and conjectured that equality holds \cite{Ku75}; see the statement in \cite[\S1]{SZ04}.

The values $N(2)=3$ and $N(3)=6$ are classical (Higman; see \cite[\S1]{SZ04}). Vaughan-Lee proved $N(4)=10$ in characteristic $0$ with a computer algorithm for graded algebras \cite{VL93}. For $n=5$, the recursion $N(n)\le 2N(n-1)+1$, attributed to \cite{Hi56}, gives $N(5)\le 21$. To our knowledge this was the best published upper bound; see the statement in the recent preprint \cite[\S1.2]{Go26}. Shestakov and Zhukavets \cite{SZ04} used Vaughan-Lee's superalgebra reduction \cite{VL98}. It reduces the case $n=5$ to $k$-generator $\mathrm{Nil}_5$-superalgebras with $k\le5$. They proved the case $k=2$ \cite[Theorem~3.1]{SZ04} and called the general case ``a huge computation, even on a supercomputer'' \cite[p.~116]{SZ04}. Eick computed the relatively free $2$-generator algebra $A(2,5,F)$ in characteristic $0$ by a nilpotent quotient algorithm; it has dimension $988$ and nilpotency degree $15$ \cite[Theorem~2 and \S4.6]{Ei11}. She notes that this gives Kuzmin's conjecture for $d=2$ generators and $n=5$ \cite[\S1]{Ei11}. In our terms this covers the partitions $\lambda\vdash15$ with at most two rows, which also have $k(\lambda)\le2$. Nil algebras over other fields are treated in \cite{Lo12,LS13}.

\ifUnconditional
\begin{mainthm}
Over fields of characteristic zero, $N(5)=15$.
\end{mainthm}
\begin{proof}
The lower bound $N(5)\ge15$ is Kuzmin's theorem \cite{Ku75}. For the upper bound, Sections~\ref{sec:reduction}--\ref{sec:soundness} reduce $N(5)\le15$ to the finite hypothesis (H) of Corollary~\ref{cor:main} at the prime $p=65521$. The certificates of the archive \cite{ARCH} satisfy (H), as checked by the complete chains described in Sections~\ref{sec:certs}--\ref{sec:results}.
\end{proof}
\noindent This is a computer-assisted proof. The finite computations have been independently checked as described below, but have not been formally verified in a proof assistant, and the work has not yet been reviewed by a human expert.
\else
\begin{mainthm}
Assume the sufficient trusted base (A) of Section~\ref{sec:trust}, and that the stored certificate chain at the prime $p=65521$ satisfies hypothesis (H) of Corollary~\ref{cor:main}, i.e.\ conditions (C0)--(C5) of Lemma~\ref{lem:suff} for every shape of degree $8$--$14$ and condition (C6) for every $\lambda\vdash15$. Then every associative algebra over a field of characteristic $0$ satisfying $x^5=0$ satisfies $x_1x_2\cdots x_{15}=0$. Together with Kuzmin's lower bound, $N(5)=15$.
\end{mainthm}
\fi

\noindent\emph{Status of the hypothesis.} Hypothesis (H) is exactly the list of checks that one \emph{complete chain} performs (Section~\ref{sec:levels}). At $p=65521$ two complete chains have checked it. (a)~Independent complete-chain verification (\StatIndepA): the independent evaluator \texttt{klow.c} checked (C0)--(C5) for all \NklowShapes{} kernels of degrees $8$--$14$ and (C6) for all \NklowCerts/176 certificates, with nonzero determinants equal to the stored ones. (b)~Complete-chain coverage by the original engine (\StatCoverA): the separate verifier with the original engine re-checked \NverAlow/328 kernels of degrees $8$--$13$, \NverAfourteen/135 of degree $14$ and \NcertokA/176 certificates, and its hardened version with strict input validation passed on \NhardShapes/463 kernels and \NhardCerts/176 certificates. At $p=65519$ only complete-chain coverage by the original engine is reported (\StatCoverB), without independent reconstruction. Table~\ref{tab:status} gives the status of every stage.

\subsection*{Outline of the method}
\begin{enumerate}[leftmargin=*]
\item \emph{Reduction to multiplicities} (\S\ref{sec:reduction}). The statement is equivalent to $m_\lambda=0$ for all $176$ partitions $\lambda\vdash15$. Here $m_\lambda$ is the multiplicity of the Specht module $S^\lambda$ in $P_{15}/(P_{15}\cap I)$, where $I$ is the T-ideal generated by $x^5$.
\item \emph{Highest-weight reformulation} (\S\ref{sec:hw}). We have $m_\lambda=f_\lambda-\rank_\Q M_\lambda$, where $M_\lambda[r,T]=\ip{r}{e_T}$. Here $r$ runs over a spanning set of the relations of weight $\lambda$, and $e_T$ runs over the $f_\lambda$ standard polytabloids. A full rank modulo any prime $p$ implies $m_\lambda=0$ (Lemma~\ref{lem:modp}).
\item \emph{The Pieri lift} (\S\S\ref{sec:modular}--\ref{sec:L}). For $p>15$, the possible null vectors at degree $15$ lie in an explicit space, of dimension $D_\lambda=\sum_a d_{\lambda-\varepsilon_a}$. It is built from the degree-$14$ null spaces by an explicit highest-weight lifting operator $v_a$ (Theorem~\ref{thm:L}). The same statement, applied at every degree, gives a \emph{tower} (\S\ref{sec:tower}).
\item \emph{Certified computation} (\S\S\ref{sec:soundness}--\ref{sec:results}). Starting from direct kernels at degree $8$, we lift degree by degree to $14$. At every level the null space comes with a rank witness. At degree $15$ we exhibit, for every $\lambda$, a nonsingular $D_\lambda\times D_\lambda$ minor of the test matrix. The maximum is $D_{(5,4,3,2,1)}=120$, against $f_{(5,4,3,2,1)}=292{,}864$. Section~\ref{sec:levels} states which of these witnesses have been rechecked, and by what.
\end{enumerate}

The method computes Specht isotypic ranks modulo $p$. This idea also appears in the publicly available code accompanying the recent work of Goel \cite{Go26}, where it is used for $(n,m)=(4,10)$. We report this from our literature search. That archive has not been fully audited, and we have not established whether it also constructs lifted coordinate spaces of the kind used here. Explicit one-box Pieri inclusions of polynomial $GL$-modules, and their computer implementation, are not new. Our lifting operator $v_a$ (Definition~\ref{def:lift}) is Olver's one-box inclusion \cite{Ol82}, in the form given in \cite[\S1.2, (1.4)--(1.5)]{SW11}, evaluated on a highest-weight vector and with the new letter appended on the right instead of the left. The sign $(-1)^s$ and the denominators $D(j_t)$ agree term by term with Olver's coefficients, and the two vectors coincide: both are highest-weight vectors of weight $\lambda$ in $L(\mu)\otimes V$ with the same $x_a$-component, and this highest-weight space is one-dimensional. Explicit Pieri maps, including the general skew case, go back to Olver \cite{Ol82} and Maliakas--Olver \cite{MO92}. Non-recursive formulas are given in \cite{HMS21}, and Olver's formula is implemented in the Macaulay2 package \texttt{PieriMaps} \cite{Sa09}. We compared $v_a$ with \texttt{PieriMaps} on all one-box additions with $2\le|\lambda|\le5$ for $GL_3$ and $GL_5$ ($46$ cases) \cite[\texttt{K-NOV2/PIERIMAPS.md}]{ARCH}. After mirroring the tensor factors, the two maps agree exactly when highest-weight vectors are normalized as products of column wedges; in the tableau basis of \texttt{PieriMaps} they differ by the scalar $\lambda_a$. We claim no novelty for $v_a$.

Other ingredients are known as well. Sch\"utzer's recent tables of identities of matrix algebras \cite{Sch26} use certified upper bounds for PI multiplicities systematically. These come from highest-weight evaluation and from minors that are nonzero modulo a prime. They are valid for any subset of the equations, because dropping equations only enlarges the kernel. Those tables also propagate bounds from degree $d$ to $d+1$. The available documentation describes degree propagation at the level of integer multiplicity intervals through the one-box Pieri rule. We have not established whether the underlying unavailable implementation also constructs equivalent lifted coordinate spaces. Vaughan-Lee's graded-algebra algorithm \cite[\S2]{VL93}, a variant of the nilpotent quotient algorithm (generalized in \cite[\S3]{Ei11}), computes a basis of $A/A^{c+1}$ from one of $A/A^{c}$. It introduces new generators for the products of basis elements of weight $c-1$ with generators (a covering algebra), substitutes basis elements of all weights into all partial linearizations of the identities, and factors out the subspace so obtained. This is the quotient-side counterpart of the inclusion $J_d^\perp\subseteq J_{d-1}^\perp\otimes V$ used below, including the substitution of lower-degree elements into the identity (our relations $R_d$), and it too performs the computation at each degree in coordinates inherited from the previous degree. It works with whole homogeneous components rather than highest-weight multiplicity spaces, uses no Pieri lifts, and, since all substitutions are made, produces exact kernels rather than certified containing spaces. Eick's algorithm for $A(d,n,F)$ \cite[\S4.1]{Ei11} proceeds in the same way: from the class-$c$ quotient $B_c$ it forms the covering algebra $B_c^*$ and factors out the span of the images of $b_1^n$ under $\mathrm{Aut}(B_c)$; this is again exact, on the whole $d$-generator algebra, without isotypic compression. For $N(4)=10$ Vaughan-Lee first reduced the problem, using Young-symmetrizer idempotents and tensor products with commutative and Grassmann-type algebras, to eight computations in $3$- and $4$-generator (super)algebras. He carried these out modulo $7$ and transferred the result to characteristic $0$ by an integrality argument \cite[\S3]{VL93}; our Lemma~\ref{lem:modp} plays the same role. The fill-and-reduce method \cite[\S2]{BMP16} lifts identities of degree $n$ to their consequences in degree $n+1$ and separates old from new identities in each isotypic component. All of its rank computations take place in the full multiplicity coordinates.

We combine explicit highest-weight Pieri inclusions with recursively certified containing spaces for polynomial identity kernels. At each degree, the surviving multiplicity space of every isotypic component is represented by a space of highest-weight vectors. A rank witness certifies that this space contains every genuine survivor (Lemmas~\ref{lem:tower} and~\ref{lem:wit}). The rank computation at the next degree is then performed in coordinates inherited, through the lifts $v_a$, from the surviving spaces at the preceding degree, rather than in the full Specht multiplicity space. Further valid identities then cut the lifted space down. The chain closes with independently checkable modular rank certificates (Theorem~\ref{thm:L}). Applied to the identity $x^5=0$, the method reduces the largest final rank test from $292{,}864$ columns to $120$. To our knowledge, certified containing highest-weight kernels, lifted one box at a time to serve as the coordinates of the next degree's rank problem, have not previously been used for polynomial identities. Each ingredient is known: explicit Pieri inclusions \cite{Ol82,MO92,SW11,HMS21,Sa09}; modular rank witnesses and the validity of sampled equations for upper bounds \cite{Sch26}; and degree-by-degree construction in inherited coordinates on the quotient side \cite{VL93,Ei11}. Our contribution is their combination into a recursive certified tower, and its application to $(n,m)=(5,15)$. This statement is qualified: we consulted \cite{VL93,Ei11} in full, but not the full text of \cite{VL98}, nor the manuscript that accompanies \cite{Sch26}. To our knowledge, no proof of $N(5)=15$, and no upper bound below $21$, has previously appeared (literature search of 6 December 2026; several databases were unavailable at the time, see \cite[\texttt{K-NOV2/NOVELTY-FINAL.md}]{ARCH}).

\section{Reduction to Specht multiplicities}\label{sec:reduction}

Throughout, $F\langle X\rangle$ is the free associative algebra \emph{without unit} on a countable set $X$. A \emph{word} is a nonempty monomial. Let $I\subset \Q\langle X\rangle$ be the T-ideal generated by $x^5$, i.e.\ the smallest ideal that contains $x^5$ and is stable under all endomorphisms. For $n\ge1$ let
\[ s_n(y_1,\dots,y_n)=\sum_{\sigma\in S_n} y_{\sigma(1)}\cdots y_{\sigma(n)}. \]

\begin{lemma}[linearisation]\label{lem:lin}
Over a field of characteristic $0$, the T-ideal generated by $x^n$ equals the T-ideal generated by $s_n$.
\end{lemma}
\begin{proof}
$s_n(x,\dots,x)=n!\,x^n$. Conversely, $s_n(x_1,\dots,x_n)$ is the multilinear component of $(x_1+\dots+x_n)^n$. T-ideals over an infinite field are multihomogeneous (Vandermonde), so this component lies in the T-ideal generated by $x^n$.
\end{proof}

Hence $I$ is spanned by the elements $a\,s_5(g_1,\dots,g_5)\,b$, where $a,b$ are words or empty and the $g_i$ are arbitrary polynomials. Expanding multilinearly, $I$ is spanned by the elements $a\,s_5(u_1,\dots,u_5)\,b$ with $u_i$ words.

\noindent\emph{What soundness needs.} Every certificate below is a rank statement about finitely many explicit rows, each of which is an integer linear combination of the generators $a\,s_5(u_1,\dots,u_5)\,b$. Soundness uses only two facts: (1) every row used is a valid relation, i.e.\ lies in $I$ (or, modulo $p$, in the span $J$ of Section~\ref{sec:modular}); and (2) the rank reached is large enough. It never uses that the rows \emph{span} the relations (completeness). Completeness matters only for whether full rank is attainable at all; see Remark~\ref{rem:tspace}.

Let $P_d$ be the space of multilinear polynomials in $t_1,\dots,t_d$, and $M_d=P_d/(P_d\cap I)$. Then $S_d$ acts on $M_d$ by permuting variables, and over $\Q$
\[ M_d\cong\bigoplus_{\lambda\vdash d} m_\lambda S^\lambda, \]
where $S^\lambda$ is the Specht module.

\begin{lemma}\label{lem:Md}
The following are equivalent: (i) every algebra in $\mathrm{Nil}_5$ over every field of characteristic $0$ satisfies $x_1\cdots x_{15}=0$; (ii) $t_1\cdots t_{15}\in I$; (iii) $M_{15}=0$; (iv) $m_\lambda=0$ for all $\lambda\vdash 15$.
\end{lemma}
\begin{proof}
The equivalence (iii)$\Leftrightarrow$(iv) is immediate.

(ii)$\Rightarrow$(iii): $P_{15}\cap I$ is $S_{15}$-stable, so if it contains $t_1\cdots t_{15}$ it contains every multilinear monomial.

(iii)$\Rightarrow$(ii) is trivial.

(ii)$\Rightarrow$(i): let $K\supseteq\Q$ and $A\in\mathrm{Nil}_5(K)$. The identities of $A$ form a T-ideal containing $x^5$, hence containing $I$ by Lemma~\ref{lem:lin}, whose generators are defined over $\Q$.

(i)$\Rightarrow$(ii): apply (i) to the relatively free algebra $\Q\langle X\rangle/I$.
\end{proof}

The lower bound $N(5)\ge15$ is Kuzmin's theorem \cite{Ku75}: an algebra in $\mathrm{Nil}_5$ with a nonzero product of length $14$; see \cite[\S1]{SZ04} and \cite{Lo12}. (We have not seen Kuzmin's paper. The lower bound and the bibliographic data are cited via \cite{SZ04} and \cite{Lo12}.) If $M_{15}=0$, then $M_d=0$ for all $d\ge 15$, since $P_{d}\ni t_1\cdots t_d=(t_1\cdots t_{15})\,t_{16}\cdots t_d$. Therefore:

\begin{corollary}\label{cor:goal}
$N(5)=15$ if and only if $m_\lambda=0$ for all $176$ partitions $\lambda\vdash 15$.
\end{corollary}

\begin{remark}[hook classes]
For a partition $\lambda$, let $k(\lambda)=\min\{e+o: \lambda_{e+1}\le o\}$, where $\lambda_i=0$ beyond the length. By Vaughan-Lee's reduction \cite{VL98} (see \cite[\S2]{SZ04}) and the Berele--Regev hook theorem \cite{BR87}, $m_\lambda$ is detected by superalgebras on $k(\lambda)$ homogeneous generators. Among $\lambda\vdash15$ there are $2,25,82,66,1$ partitions with $k=1,\dots,5$. The only partition with $k=5$ is the staircase $(5,4,3,2,1)$. The Shestakov--Zhukavets theorem \cite[Theorem~3.1]{SZ04} is equivalent to $m_\lambda=0$ for the $27$ partitions with $k\le2$. We use $k$ only for bookkeeping. Our method does not use superalgebras.
\end{remark}

\begin{remark}[T-space and T-ideal; not used in any proof below]\label{rem:tspace}
Let $V_n$ be the linear span of all $s_n(u_1,\dots,u_n)$ with $u_i$ words. In characteristic $0$, $V_n$ equals the T-ideal generated by $x^n$; this is the ``well known'' fact quoted in \cite[\S1]{SZ04}. It explains why our rows, which are elements of $V_5$ (no outer factors), can reach full rank. It is \emph{not} part of the soundness argument (see ``What soundness needs'' above). A short proof: $V_n$ is stable under endomorphisms and hence, over an infinite field of characteristic $0$, under taking multihomogeneous components and linearisations. From $s_n(x,\dots,x,x^2)=n!\,x^{n+1}$ and linearisation in a new variable $y$, $L=\sum_{j=0}^{n}x^jyx^{n-j}\in V_n$. Since $s_n(x,\dots,x,xy)=(n-1)!\,(L-yx^n)$ and $s_n(x,\dots,x,yx)=(n-1)!\,(L-x^ny)$, both $yx^n$ and $x^ny$ lie in $V_n$. Substituting $x\mapsto\sum_i t_iv_i$ and taking the component multilinear in $t_1,\dots,t_n$ gives $y\,s_n(v_1,\dots,v_n)\in V_n$ and $s_n(v_1,\dots,v_n)\,y\in V_n$ for all words $y,v_i$. So left and right multiplication by a word maps every generator of $V_n$ into $V_n$; by linearity it maps $V_n$ into $V_n$. Thus $V_n$ is a two-sided ideal, stable under endomorphisms and containing $x^n$, so it contains the T-ideal. The reverse inclusion is clear.
\end{remark}

\section{Highest-weight reformulation and polytabloids}\label{sec:hw}

Fix $\lambda\vdash d$ and $\ell\ge\ell(\lambda)$. Let $V=\spn(x_1,\dots,x_\ell)$ and $W_d=V^{\otimes d}$, the degree-$d$ part of $F\langle x_1,\dots,x_\ell\rangle$, with the basis of words. Let $\ip{\cdot}{\cdot}$ be the symmetric bilinear form for which words are orthonormal. $GL_\ell$ acts on letters and $S_d$ on positions.

For $i\neq j$, let $E_{ij}$ be the derivation of $F\langle X\rangle$ with $x_j\mapsto x_i$ and $x_k\mapsto0$ for $k\ne j$. On words, $E_{ij}$ replaces one letter $j$ by $i$, summed over positions. Let $E_{ii}$ count the letters $i$. Put $e_i=E_{i,i+1}$ (raising) and $f_i=E_{i+1,i}$ (lowering). Then $\ip{E_{ij}u}{w}=\ip{u}{E_{ji}w}$ for words $u,w$. The weight of a word is $(\#1,\dots,\#\ell)$. For a subspace $X\subseteq W_d$ (over any field), set
\[ \HW_\nu(X)=\{x\in X \text{ of weight }\nu : e_ix=0 \text{ for all } i\}. \]

\begin{lemma}[polarisation]\label{lem:polar}
Over $\Q$, $W_d/(I\cap W_d)\cong\bigoplus_{\nu\vdash d,\ \ell(\nu)\le\ell} m_\nu\, L_\Q(\nu)$ as $GL_\ell$-modules, where $L_\Q(\nu)$ is the irreducible polynomial representation with highest weight $\nu$.
\end{lemma}
\begin{proof}
\emph{Actions.} $S_d$ acts on $P_d$ on the left by permuting variables, $\sigma\cdot(t_{i_1}\cdots t_{i_d})=t_{\sigma(i_1)}\cdots t_{\sigma(i_d)}$, and we make $P_d$ a right $\Q S_d$-module by $f\cdot\sigma:=\sigma^{-1}\cdot f$. On $V^{\otimes d}$, $S_d$ acts on the left by permuting positions, $\sigma\cdot(v_1\otimes\cdots\otimes v_d)=v_{\sigma^{-1}(1)}\otimes\cdots\otimes v_{\sigma^{-1}(d)}$, and $GL_\ell$ acts diagonally; the two actions commute. Right $\Q S_d$-modules obtained from left modules by inversion, such as $M_d$ and $S^\nu$, are used in the same way below.

\emph{The balanced map.} Define $\Phi\colon P_d\times V^{\otimes d}\to W_d$ on monomials and pure tensors by substitution, $\Phi(t_{i_1}\cdots t_{i_d},\,v_1\otimes\cdots\otimes v_d)=v_{i_1}v_{i_2}\cdots v_{i_d}$, and extend bilinearly. It is balanced: with $m=t_{i_1}\cdots t_{i_d}$ and $w=v_1\otimes\cdots\otimes v_d$, we have $m\cdot\sigma=t_{\sigma^{-1}(i_1)}\cdots t_{\sigma^{-1}(i_d)}$, so $\Phi(m\cdot\sigma,w)=v_{\sigma^{-1}(i_1)}\cdots v_{\sigma^{-1}(i_d)}$; and $\sigma\cdot w=w'$ with $w'_k=v_{\sigma^{-1}(k)}$, so $\Phi(m,\sigma\cdot w)=w'_{i_1}\cdots w'_{i_d}=v_{\sigma^{-1}(i_1)}\cdots v_{\sigma^{-1}(i_d)}$. Hence $\Phi$ induces a linear map $P_d\otimes_{\Q S_d}V^{\otimes d}\to W_d$, which is $GL_\ell$-equivariant because substitution is multilinear in the $v_i$. Since $P_d$ is the right regular module, free of rank one on $t_1\cdots t_d$, and $\Phi(t_1\cdots t_d,w)=w$ (identifying words with tensors), the induced map is an isomorphism, with inverse $w\mapsto t_1\cdots t_d\otimes w$.

Let $J=P_d\cap I$. It is $S_d$-stable, hence a right submodule. Since $\Q S_d$ is semisimple, $P_d=J\oplus J'$ as right modules, so $W_d=\Phi(J\otimes V^{\otimes d})\oplus\Phi(J'\otimes V^{\otimes d})$. The image of $J\otimes_{\Q S_d}V^{\otimes d}$ is contained in $I\cap W_d$, because $\Phi(f,w)$ is obtained from $f$ by a linear substitution and T-ideals are closed under linear substitutions. Conversely, a multihomogeneous $g\in I\cap W_d$ of multidegree $\alpha$ satisfies $g=\frac{1}{\alpha!}(\mathcal{L}g)(x_{i_1},\dots,x_{i_d})$, where $\mathcal{L}g\in J$ is its full linearisation; so $I\cap W_d=\Phi(J\otimes V^{\otimes d})$. Hence $W_d/(I\cap W_d)\cong M_d\otimes_{\Q S_d}V^{\otimes d}\cong\bigoplus m_\nu (S^\nu\otimes_{\Q S_d}V^{\otimes d})$. By Schur--Weyl duality, $S^\nu\otimes_{\Q S_d} V^{\otimes d}\cong L_\Q(\nu)$ if $\ell(\nu)\le\ell$ and $0$ otherwise ($S^\nu$ regarded as a right module by inversion; over $\Q$ it is self-dual, so this is the usual statement).
\end{proof}

Let $I_\lambda=I\cap(W_d)_\lambda$ be the weight-$\lambda$ relations, and $H_\lambda=\HW_\lambda(W_d\otimes\Q)$.

\begin{lemma}\label{lem:mhw}
$m_\lambda=\dim_\Q(I_\lambda^\perp\cap H_\lambda)$, where $\perp$ is taken inside $(W_d)_\lambda$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:polar}, $m_\lambda$ is the number of highest-weight vectors of weight $\lambda$ in $W_d/I_{W}$, where $I_W=I\cap W_d$. In a polynomial $GL_\ell$-module over $\Q$, the weight-$\lambda$ space is the direct sum of the highest-weight vectors and $\sum_i f_i(\text{weight }\lambda+\alpha_i)$. Since $I_W$ is $f_i$-stable,
\[ m_\lambda=\dim (W_d)_\lambda-\dim\big(I_\lambda+\textstyle\sum_i f_i(W_d)_{\lambda+\alpha_i}\big). \]
Here $\alpha_i=\varepsilon_i-\varepsilon_{i+1}$. The form is nondegenerate on $(W_d)_\lambda$ (orthonormal basis), and $e_i$ is adjoint to $f_i$. Hence $(\sum_i f_i(W_d)_{\lambda+\alpha_i})^\perp=H_\lambda$, and $\dim(A+B)^\perp=\dim(A^\perp\cap B^\perp)$.
\end{proof}

\subsection*{Polytabloids}
Identify $(W_d)_\lambda$ with the permutation module $M^\lambda$: the word $w$ corresponds to the tabloid whose row $r$ contains the positions $q$ with $w_q=r$. For a tableau $T$ of shape $\lambda$ filled with the positions $1,\dots,d$, let $w_T$ be the word with $(w_T)_q=$ the row of $q$ in $T$. Let $C_T$ be the column stabiliser, and set
\[ e_T=\sum_{\tau\in C_T}\mathrm{sgn}(\tau)\,\tau\cdot w_T. \]
This is James's polytabloid.

\begin{lemma}\label{lem:poly}
\begin{enumerate}[label=(\alph*)]
\item $e_ie_T=0$ over $\Z$ for every $i$.
\item Let $u$ be a word. For each column $c$ of $T$, list its entries from top to bottom as $q^c_1,\dots,q^c_{h_c}$ (for standard $T$, $q^c_1<\dots<q^c_{h_c}$). If, for every column $c$, the sequence $(u_{q^c_1},\dots,u_{q^c_{h_c}})$ is a permutation $\pi_c$ of $(1,\dots,h_c)$, i.e.\ $\pi_c(i)=u_{q^c_i}$, then
\[ \ip{u}{e_T}=\prod_{c\ \text{column of }T}\mathrm{sgn}(\pi_c). \]
Otherwise $\ip{u}{e_T}=0$. The pairing sign is thus the \emph{product} of the permutation signs over all columns of $T$.
\item The standard polytabloids $\{e_T: T\in\SYT(\lambda)\}$ are linearly independent modulo every prime $p$. Over $\Q$ they form a basis of $H_\lambda$. Hence $\dim H_\lambda=f_\lambda:=|\SYT(\lambda)|$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Every word in the support of $e_T$ has, in each column, the letters $1,\dots,h$ once each. A term of $e_ie_T$ arises by changing an $i+1$ in some column into $i$. That column then contains the letter $i$ twice, at positions $q,q'$. The same word arises from the term $(q\,q')\tau$ with opposite sign, and these terms cancel in pairs.

(b) Write $\tau\in C_T$ as $\tau=\prod_c\tau_c$, with $\tau_c$ permuting the entries of column $c$; then $\mathrm{sgn}\,\tau=\prod_c\mathrm{sgn}\,\tau_c$. We have $(\tau w_T)_q=(w_T)_{\tau^{-1}q}$, and $(w_T)_{q^c_j}=j$. Hence $\tau w_T=u$ if and only if, for every column $c$, $\tau_c^{-1}(q^c_i)=q^c_{\pi_c(i)}$ for all $i$, where $\pi_c(i)=u_{q^c_i}$. So such a $\tau$ exists exactly when every $\pi_c$ is a permutation, and it is then unique. The permutation $q^c_i\mapsto q^c_{\pi_c(i)}$ of the entries of column $c$ is conjugate to $\pi_c$, so $\mathrm{sgn}\,\tau_c=\mathrm{sgn}\,\pi_c$, and the coefficient of $u$ in $e_T$ is $\prod_c\mathrm{sgn}\,\pi_c$. This is the convention of the two independent derivations behind the code: \cite[\texttt{K-CHK/DERIVATION.md}, Lemma~5, item~6]{ARCH} (letters $1,\dots,h$) and \cite[\texttt{K-LCHK/DERIVATION-L.md}, \S0]{ARCH} (letters $0,\dots,h-1$, a relabelling). Both state the rule column by column; the overall sign is the product over columns of the column permutation signs. The implementations were tested against the literal expansion of $e_T$: for every $\lambda\vdash d\le7$ and six shapes of size $8$ \cite[\texttt{K-CHK/DERIVATION.md}, Lemma~5, item~5]{ARCH}, and on $2340$ words over $75$ shapes for the C engine (\S\ref{sec:trust}, (T2)).

(c) The polytabloid $e_T$ involves the tabloid $\{T\}$ (that is, the word $w_T$) with coefficient $1$. For $T$ standard, every other tabloid it involves is strictly smaller than $\{T\}$ in James's total order on tabloids \cite[Def.~3.10, Lemma~8.3]{Ja78}. Distinct standard $T$ give distinct $\{T\}$. Linear independence over $\Z$ with unitriangular leading coefficients follows, and hence independence modulo every $p$. This is James's standard basis theorem \cite[Ch.~8, pp.~29--33, Theorem~8.4]{Ja78}. (The chapter and pages were verified from the publisher's metadata. The numbers 3.10, 8.3 and 8.4 are cited via secondary sources and were not checked against the text.) Over $\Q$, $\dim H_\lambda$ equals the multiplicity of $L_\Q(\lambda)$ in $V^{\otimes d}$, which is $f_\lambda$ by Schur--Weyl duality \cite[Appendix~2, Theorem~A2.4 and (A2.158)]{St99}. Together with (a), this gives a basis.
\end{proof}

\begin{corollary}\label{cor:rank}
Let $\mathcal{R}$ be any spanning set of $I_\lambda$, and $M_\lambda[r,T]=\ip{r}{e_T}$ for $r\in\mathcal{R}$ and $T\in\SYT(\lambda)$. Then $m_\lambda=f_\lambda-\rank_\Q M_\lambda$.
\end{corollary}
\begin{proof}
Lemma~\ref{lem:mhw} and Lemma~\ref{lem:poly}(c): $I_\lambda^\perp\cap H_\lambda$ is the kernel of $c\mapsto(\ip{r}{\sum_Tc_Te_T})_r$.
\end{proof}

We may take $\ell=\ell(\lambda)$. The endomorphism $x_j\mapsto0$ ($j>\ell$) preserves $I$ and fixes $F\langle x_1,\dots,x_\ell\rangle$. So $I\cap F\langle x_1,\dots,x_\ell\rangle$ is spanned by the generators $a\,s_5(u_1,\dots,u_5)\,b$ whose letters lie in $\{1,\dots,\ell\}$. Let $\mathcal{G}_\lambda$ be the finite set of these generators of weight $\lambda$. Each lies in the $\Z$-span of words, and so $M^{\mathrm{full}}_\lambda:=(\ip{g}{e_T})_{g\in\mathcal{G}_\lambda,T}$ is an integer matrix.

\begin{lemma}[from $\Fp$ to $\Q$]\label{lem:modp}
Let $p$ be any prime. If $\ker_{\Fp}(M^{\mathrm{full}}_\lambda\bmod p)=0$, then $m_\lambda=0$ over $\Q$, hence over every field of characteristic $0$. In particular, if some integer relations $r_1,\dots,r_{f_\lambda}\in I_\lambda$ have $\det(\ip{r_j}{e_T})\not\equiv0\pmod p$, then $m_\lambda=0$.
\end{lemma}
\begin{proof}
A nonzero $r\times r$ minor modulo $p$ is the reduction of a nonzero integer minor, so $\rank_{\Fp}\le\rank_\Q$. Rows that are relations span a subspace of $I_\lambda$, which can only lower the rank. Apply Corollary~\ref{cor:rank}. For an extension field $K\supseteq\Q$, the relations are defined over $\Q$, so $M_{15}^K=M_{15}^\Q\otimes K$.
\end{proof}

A rank deficiency modulo $p$ proves nothing. The rest of the paper constructs, for every $\lambda\vdash15$, a certificate that $\ker_{\Fp}M_\lambda^{\mathrm{full}}=0$ without forming $M^{\mathrm{full}}_\lambda$.

\section{Modular inputs}\label{sec:modular}

Fix a prime $p$ and let $\kk=\Fpb$ be an algebraic closure of $\Fp$. (We write $\kk$ rather than $K$, since $K$ denotes a field of characteristic $0$ in Section~\ref{sec:reduction} and kernel matrices in Section~\ref{sec:soundness}.) Let $J_d\subseteq W_d\otimes\Fp$ be the $\Fp$-span of the reductions of all generators $a\,s_5(u_1,\dots,u_5)\,b$ of degree $d$ ($a,b$ words or empty, $u_i$ words, letters in $\{1,\dots,\ell\}$). \emph{$J=\bigoplus_d J_d$ is the only modular object used.} We never use the T-ideal of $x^5$ over $\Fp$, which differs from $J$ in small characteristic. By construction $J_{d-1}\otimes V\subseteq J_d$ and $V\otimes J_{d-1}\subseteq J_d$. For an $\Fp$-subspace $X\subseteq W_d\otimes\Fp$ write $X_\kk=X\otimes_{\Fp}\kk\subseteq W_d\otimes\kk$; thus $(J_d)_\kk$ is the $\kk$-span of the same generators. The form $\ip{\cdot}{\cdot}$ has the words as an orthonormal basis over every field, so $\dim A^\perp=\dim W-\dim A$; perpendicular spaces of $\Fp$-subspaces are taken in $W_d\otimes\Fp$, and of $\kk$-subspaces in $W_d\otimes\kk$.

\subsection*{Representations over $\kk$}
All representation theory is done over $\kk$, with the general linear group $GL_\ell$ as an algebraic group over $\kk$. A \emph{homogeneous polynomial representation of degree $d$} is a representation whose matrix coefficients are homogeneous polynomials of degree $d$ in the matrix entries $g_{ij}$. Such representations are the same as modules over the Schur algebra
\[ S(\ell,d)=\mathrm{End}_{\kk S_d}(V_\kk^{\otimes d}), \]
where $S_d$ permutes positions \cite[\S2.4 and Theorem~(2.6c)]{Gr80} (section and theorem numbers cited via a secondary source). Green works with the group $GL_\ell(\kk)$ of $\kk$-points over the \emph{infinite} field $\kk$; the image of $\kk\,GL_\ell(\kk)$ in $\mathrm{End}(V_\kk^{\otimes d})$ is $S(\ell,d)$ \cite[\S2.4]{Gr80}, so a subspace of $W_d\otimes\kk$ is an $S(\ell,d)$-submodule if and only if it is stable under all substitutions $g\in GL_\ell(\kk)$. We never identify these modules with modules for the finite group $GL_\ell(\Fp)$, and nothing below uses that group.

Two elementary facts are used repeatedly. (i) Every $E_{ij}$ acts on $W_d\otimes\kk$ as a sum, over positions, of the matrix unit acting in one position; it commutes with all position permutations, so $E_{ij}\in S(\ell,d)$. Likewise the divided powers $E_{ij}^{(k)}$, $i\ne j$, which on words replace $k$ letters $j$ by $i$ in all possible ways, commute with position permutations and lie in $S(\ell,d)$. (ii) If $Z\subseteq W_{d-1}\otimes\kk$ is an $S(\ell,d-1)$-submodule, then $Z\otimes V_\kk\subseteq W_d\otimes\kk$ is stable under $GL_\ell(\kk)$ (which acts diagonally), hence an $S(\ell,d)$-submodule.

\begin{lemma}\label{lem:Jmodule}
\begin{enumerate}[label=(\alph*)]
\item $(J_d)_\kk$ is stable under every linear substitution $x_j\mapsto\sum_ig_{ij}x_i$ with $g\in M_\ell(\kk)$, and under every $E_{ij}$. In particular it is an $S(\ell,d)$-submodule of $W_d\otimes\kk$.
\item $(J_d)_\kk^\perp=(J_d^\perp)_\kk$ is stable under the transposed action: if $(J_d)_\kk$ is stable under $g$, then $(J_d)^\perp_\kk$ is stable under $g^{\mathsf T}$. Hence $(J_d^\perp)_\kk$ is stable under $GL_\ell(\kk)$ and under all $E_{ij}$, and is an $S(\ell,d)$-submodule.
\item Every $S(\ell,d)$-submodule of $W_d\otimes\kk$, in particular $(J_d)_\kk$ and $(J_d^\perp)_\kk$, is stable under the lowering and raising operators $E_{ij}$ and under the divided powers $E_{ij}^{(k)}$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Directly from the generators: the substitution is an algebra endomorphism, so it maps $a\,s_5(u_1,\dots,u_5)\,b$ to $\tilde a\,s_5(\tilde u_1,\dots,\tilde u_5)\,\tilde b$, where $\tilde a,\tilde b,\tilde u_k$ are the images of the words $a,b,u_k$. Each image is a $\kk$-linear combination of words of the same length. Since the product is multilinear and $s_5$ is multilinear in its five arguments, the result is a $\kk$-linear combination of generators $a'\,s_5(u'_1,\dots,u'_5)\,b'$ of the same degree. The same argument with the Leibniz rule shows that the derivation $E_{ij}$ maps each generator to a sum of generators. (b) $\ip{\cdot}{\cdot}$ has an orthonormal basis of words defined over $\Fp$, so the orthogonal complement of $(J_d)_\kk$ is cut out by the same $\Fp$-linear equations as $J_d^\perp$, whence $(J_d)_\kk^\perp=(J_d^\perp)_\kk$. For $g\in M_\ell(\kk)$ acting by $g^{\otimes d}$ on $W_d\otimes\kk$, the adjoint with respect to the form is $(g^{\mathsf T})^{\otimes d}$; so $\ip{gx}{y}=\ip{x}{g^{\mathsf T}y}$, and if $g$ preserves $(J_d)_\kk$ then $g^{\mathsf T}$ preserves its complement. As $g$ runs over $GL_\ell(\kk)$, so does $g^{\mathsf T}$. Similarly $\ip{E_{ij}x}{y}=\ip{x}{E_{ji}y}$. (c) By fact (i), $E_{ij}$ and $E_{ij}^{(k)}$ lie in $S(\ell,d)$.
\end{proof}

\emph{Alphabets.} If $\mu$ is a weight with $\mu_i=0$ for $i>\ell'$, then words of weight $\mu$ use only the letters $1,\dots,\ell'$. The weight-$\mu$ parts of $W_d$, $J_d$ and $J_d^\perp$ therefore do not depend on $\ell\ge\ell'$, and neither does $\HW_\mu$, because $e_i$ for $i\ge\ell'$ acts as $0$ on them. Data computed for $\mu$ with $\ell(\mu)$ letters can thus be used inside $W_d$ with $\ell(\lambda)\ge\ell(\mu)$ letters.

\begin{lemma}[G2: highest-weight vectors for $p>d$]\label{lem:G2}
Let $p>d$ and let $M$ be a finite-dimensional $S(\ell,d)$-module (equivalently, a homogeneous polynomial representation of degree $d$ of the algebraic group $GL_\ell$ over $\kk$).
\begin{enumerate}[label=(\alph*)]
\item $S(\ell,d)$ is semisimple; it is a finite product of matrix algebras over $\kk$. Its simple modules are $L(\nu)$, $\nu\vdash d$, $\ell(\nu)\le\ell$; each coincides with the Weyl module $\Delta(\nu)$ and has formal character the Schur polynomial $s_\nu(x_1,\dots,x_\ell)$. In particular a finite-dimensional $S(\ell,d)$-module is determined up to isomorphism by its formal character.
\item For every weight $\nu$, $\HW_\nu(M)=\{x\in M_\nu: e_ix=0\ \forall i\}$ is the space of primitive vectors of weight $\nu$, i.e.\ vectors killed by all divided powers $E_{ij}^{(k)}$, $i<j$, $k\ge1$.
\item $\dim\HW_\nu(M)=[M:L(\nu)]$.
\item $\dim\HW_\nu(W_d\otimes\kk)=f_\nu$, and $\HW_\nu(W_d\otimes\kk)$ is spanned by the reductions of the standard polytabloids $e_T$, $T\in\SYT(\nu)$. The same holds over $\Fp$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) \emph{Semisimplicity.} Since $p>d$, $p\nmid|S_d|$, so $\Fp S_d$ and $\kk S_d=\Fp S_d\otimes\kk$ are semisimple by Maschke's theorem. Hence $V_\kk^{\otimes d}$ is a semisimple $\kk S_d$-module: $V_\kk^{\otimes d}\cong\bigoplus_{i=1}^rU_i^{\oplus n_i}$ with pairwise non-isomorphic simple $U_i$. By Schur's lemma over the algebraically closed field $\kk$, $\mathrm{End}_{\kk S_d}(U_i)=\kk$ and $\mathrm{Hom}_{\kk S_d}(U_i,U_j)=0$ for $i\ne j$, so
\[ S(\ell,d)=\mathrm{End}_{\kk S_d}(V_\kk^{\otimes d})\cong\textstyle\prod_{i=1}^rM_{n_i}(\kk), \]
a product of matrix algebras, which is semisimple. \emph{Simple modules and characters.} The simple $S(\ell,d)$-modules are indexed by partitions $\nu\vdash d$ with at most $\ell$ parts, via their highest weights \cite[(3.5a)]{Gr80} (cited via a secondary source). The Weyl module $\Delta(\nu)$ (denoted $V_{\lambda,K}$ in \cite[Ch.~5]{Gr80}) has formal character $s_\nu$ and simple head $L(\nu)$ \cite[Ch.~5]{Gr80} (chapter only; the theorem number was not verified). Over a semisimple algebra every module is semisimple, and a semisimple module with simple head is simple; hence $\Delta(\nu)=L(\nu)$ and $\mathrm{ch}\,L(\nu)=s_\nu$. The Schur polynomials $s_\nu$, $\ell(\nu)\le\ell$, are linearly independent, so a module, being a direct sum of simples, is determined by its character.

(b) $M$ has weights in $\{0,\dots,d\}^\ell$. So $E_{ij}^{(k)}$ acts as $0$ for $k>d$, and as $E_{ij}^k/k!$ for $k\le d<p$. The $e_i$ generate all $E_{ij}$, $i<j$, under commutators. Hence $\ker(\text{all }e_i)=\ker(\text{all }E^{(k)}_{ij})$ on $M_\nu$.

(c) In $L(\kappa)$, a primitive vector $v$ of weight $\nu$ generates the submodule $\mathrm{Dist}(U^-)v$ (triangular decomposition of the hyperalgebra). By simplicity this is all of $L(\kappa)$. So $\nu=\kappa$, and $v$ spans the one-dimensional $\kappa$-weight space. Primitivity is a linear condition, compatible with direct sums. Now use semisimplicity.

(d) $\mathrm{ch}(W_d)=(x_1+\dots+x_\ell)^d=\sum_{\nu\vdash d,\ell(\nu)\le\ell}f_\nu s_\nu$, a classical identity of symmetric functions \cite[Corollary~7.12.5, (7.47)]{St99}. By (a), $W_d\otimes\kk\cong\bigoplus f_\nu L(\nu)$. Then (c) gives the dimension. The $f_\nu$ standard polytabloids lie in $\HW_\nu$ by Lemma~\ref{lem:poly}(a) and are independent modulo $p$ by Lemma~\ref{lem:poly}(c). The statement over $\Fp$ follows by Lemma~\ref{lem:ext}.
\end{proof}

\begin{remark}
(1) Only the implication ``$p>d\Rightarrow S(\ell,d)$ semisimple'' proved in (a) is used, together with the characters of the simple modules. Doty and Nakano \cite{DN98} classify the semisimple Schur algebras in positive characteristic; we do not use their result. (Any statement of the form ``semisimple if and only if $p>d$'' needs a restriction on $\ell$: for $\ell=1$, $S(1,d)\cong\kk$ is always semisimple.)
(2) Without $p>d$, claim (c) fails: for example $x_2^p\in S^pV$ is killed by $e_1$ but is not primitive. This is why the hypothesis $p>15$ appears below. Every prime used in the computations ($65521$, $65519$, $32003$, $31991$) exceeds $15$.
\end{remark}

\begin{lemma}[definition over $\Fp$ and scalar extension]\label{lem:ext}
\begin{enumerate}[label=(\alph*)]
\item All spaces, operators and maps used by the certificates are defined over $\Fp$: the words and the form; the spaces $J_d$, $J_d^\perp$; the operators $E_{ij}$, $e_i$, $f_i$ (integer matrices in the word basis); the polytabloids $e_T$ (integer vectors); the lifts $v_a$ for $p>d$ (the $D(b)^{-1}$ lie in $\Fp$, Lemma~\ref{lem:D}); the stored kernel matrices and row specifications; and the matrices $A_\mu$ and $B$ of Section~\ref{sec:soundness}.
\item For a matrix $A$ over $\Fp$, $\rank_\kk A=\rank_{\Fp}A$ and $\ker_\kk A=(\ker_{\Fp}A)_\kk$. Consequently, for $\Fp$-subspaces $X,Y$ and an $\Fp$-linear map $\phi$: $\dim_\kk X_\kk=\dim_{\Fp}X$, $(X\cap Y)_\kk=X_\kk\cap Y_\kk$, $(X+Y)_\kk=X_\kk+Y_\kk$, $\phi_\kk(X_\kk)=\phi(X)_\kk$, $(X^\perp)_\kk=(X_\kk)^\perp$, and $\HW_\nu(X_\kk)=\HW_\nu(X)_\kk$. Vectors over $\Fp$ are linearly independent over $\Fp$ if and only if they are over $\kk$.
\item If $X\subseteq Y$ are $\Fp$-subspaces with $X_\kk=Y_\kk$, then $X=Y$; and $X\subseteq Y$ if and only if $X_\kk\subseteq Y_\kk$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) holds by inspection of the definitions. (b) Rank is the size of the largest nonvanishing minor, which does not depend on the field containing the entries; Gaussian elimination over $\Fp$ produces a kernel basis over $\Fp$ that remains a kernel basis over $\kk$ by the rank count. Each listed space is the image or kernel of a matrix over $\Fp$ ($X\cap Y$ is the kernel of $X\oplus Y\to W$, $\HW_\nu(X)$ is the kernel of the $e_i$ restricted to the weight-$\nu$ part of $X$, and so on). (c) Compare dimensions using (b); for the second claim, $X_\kk\subseteq Y_\kk$ gives $(X+Y)_\kk=Y_\kk$, so $X+Y=Y$.
\end{proof}

By Lemma~\ref{lem:ext}, every statement below about $\Fp$-defined spaces (inclusions, dimensions, kernels, ranks, linear independence) may be proved over $\kk$ and then holds over $\Fp$, and conversely. We use this without further comment; for instance condition $(\star)$ of Theorem~\ref{thm:L} holds over $\Fp$ if and only if it holds after extension to $\kk$.

\section{The lifting operator}\label{sec:lift}

Let $\lambda\vdash d$ and let $a$ be a removable corner of $\lambda$ (row index $a$, $1$-indexed), so that $\mu=\lambda-\varepsilon_a$ is a partition. Pad $\mu$ with zeros to length $\ell=\ell(\lambda)$. For $1\le b<a$ put
\[ D(b)=(\mu_b-b)-(\mu_a-a)-1=\lambda_b-\lambda_a+(a-b). \]

\begin{lemma}[G4: the denominators]\label{lem:D}
$D(b)$ is the content difference $c(b,\mu_b)-c(a,\lambda_a)$ between the last cell of row $b$ of $\mu$ and the new cell, where $c(i,j)=j-i$. Equivalently, $D(b)=h_\lambda(b,\lambda_a)-1$, where $h_\lambda$ is the hook length. Hence $1\le D(b)\le |\lambda|-1$. For $|\lambda|=15$, $D(b)\in\{1,\dots,14\}$, which is invertible modulo every $p>14$.
\end{lemma}
\begin{proof}
For $b<a$, $\mu_b=\lambda_b$, which gives the first identity. The cell $(b,\lambda_a)$ lies in $\lambda$. Its arm is $\lambda_b-\lambda_a$. Its leg is $a-b$: rows $b+1,\dots,a$ have length $\ge\lambda_a$, and $\lambda_{a+1}<\lambda_a$ because $a$ is removable. So $D(b)=\mathrm{arm}+\mathrm{leg}=h-1\ge a-b\ge1$. Every hook length is at most $h_\lambda(1,1)=\lambda_1+\ell(\lambda)-1\le|\lambda|$.
\end{proof}

(The earlier working notes stated $D(b)\le 15$. The sharp bound is $14$; this is harmless.)

\begin{definition}[the lift]\label{def:lift}
For $h\in\HW_\mu(W_{d-1}\otimes\Fp)$ define $u_a=h$, and recursively for $b=a-1,\dots,1$
\[ D(b)\,u_b=-\sum_{c=b+1}^{a}E_{cb}\,u_c . \]
Put
\[ v_a(h)=\sum_{b=1}^{a}u_b\otimes x_b\ \in W_d\otimes\Fp \qquad(\text{letter }x_b\text{ appended on the right}). \]
Unwinding the recursion,
\[ u_b=\sum_{b=j_0<j_1<\dots<j_s=a}(-1)^s\prod_{t<s}D(j_t)^{-1}\,E_{j_1j_0}E_{j_2j_1}\cdots E_{a\,j_{s-1}}h. \]
\end{definition}

\noindent\emph{Convention for $b=a$.} For $b=a$ the only chain is $j_0=a$ with $s=0$. Empty products are identities: the sign is $(-1)^0=1$, the empty product of the $D(j_t)^{-1}$ is $1$, and the empty composite of the $E$'s is the identity operator. So the term is $u_a=h$, in agreement with the recursion.

Since $E_{cb}$ ($c>b$) lowers the weight by $\varepsilon_b-\varepsilon_c$, $u_b$ has weight $\mu+\varepsilon_a-\varepsilon_b$, and $v_a(h)$ has weight $\lambda$.

\begin{proposition}\label{prop:hw}
$v_a(h)$ is a highest-weight vector of weight $\lambda$. Moreover $u_b\in\spn\{E_{c b}\cdots h\}\subseteq U(\mathfrak n^-)h$.
\end{proposition}
\begin{proof}
Since $e_i$ is a derivation and $e_ix_b=\delta_{b,i+1}x_i$,
\[ e_i v_a(h)=\sum_b (e_iu_b)\otimes x_b+u_{i+1}\otimes x_i\qquad(u_{a+1}:=0). \]
It therefore suffices to prove, by downward induction on $b$:
(A) $e_iu_b=0$ for $i\ne b$; and (B) $e_bu_b=-u_{b+1}$.
For $b=a$ these hold because $h$ is highest weight. We use $[e_i,E_{cb}]=\delta_{i+1,c}E_{ib}-\delta_{bi}E_{c,i+1}$, for $c>b$.

\emph{$i<b$:} both deltas vanish ($c>b\ge i+1$ forces $c\ne i+1$), and $e_iu_c=0$ for $c>b$ by (A). So $e_iu_b=0$.

\emph{$i>b$:} $e_i\sum_{c>b}E_{cb}u_c=\sum_c E_{cb}e_iu_c+E_{ib}u_{i+1}$. If $i<a$, by induction only $c=i$ survives in the first sum, contributing $-E_{ib}u_{i+1}$; the total is $0$. If $i\ge a$, all $e_iu_c$ vanish ($e_au_a=e_ah=0$) and $u_{i+1}=0$.

\emph{$i=b$:} using (A) for $c>b$,
\[ e_b\sum_{c>b}E_{cb}u_c=E_{bb}u_{b+1}-\sum_{c>b}E_{c,b+1}u_c=(E_{bb}-E_{b+1,b+1})u_{b+1}-\sum_{c>b+1}E_{c,b+1}u_c . \]
The weight of $u_{b+1}$ gives $(E_{bb}-E_{b+1,b+1})u_{b+1}=(\mu_b-\mu_{b+1}+1-\delta_{a,b+1})u_{b+1}$. The last sum equals $-D(b+1)u_{b+1}$ if $b+1<a$ (by the recursion) and is empty if $b+1=a$. In both cases the total coefficient equals $D(b)$. Indeed, if $b+1=a$ it is $\mu_{a-1}-\mu_a=D(a-1)$. If $b+1<a$ it is $\mu_b-\mu_{b+1}+1+(\mu_{b+1}-b-1)-(\mu_a-a)-1=D(b)$. Hence $e_bu_b=-D(b)^{-1}D(b)u_{b+1}=-u_{b+1}$.
\end{proof}

\begin{remark}
Formulas of this kind, which produce highest-weight vectors from a highest-weight vector by lowering operators with denominators that are linear in the weight, are classical in the theory of extremal projectors \cite{AST71,Zh89}. A related explicit lowering-operator formula for Gelfand--Tsetlin basis vectors is \cite[Theorem~2.7]{Mo06} (numbering of the arXiv version). Explicit Pieri inclusions are also constructed in \cite{HMS21}, by Olver (as presented in \cite[\S1.2]{SW11}), and in the software of \cite{Sa09}. By our comparison (\cite[\texttt{K-NOV/METHOD-NOVELTY.md}]{ARCH}), Definition~\ref{def:lift} agrees term by term with Olver's formula \cite[(1.4)--(1.5)]{SW11} on highest-weight vectors, up to mirroring (we append the new letter, Olver prepends it), and agrees with \cite{HMS21} up to normalization. We claim no priority for Proposition~\ref{prop:hw}. We include its proof because the certificates depend on the exact form of the recursion. The identity was checked independently with exact rationals in $107$ instances \cite[\texttt{K-LREV/hw\_sanity.py}]{ARCH}. It was also checked by both computational pipelines for all $\lambda\vdash d\le7$, for one- and two-level lifts (\S\ref{sec:repro}).
\end{remark}

\subsection*{Adjoint form (what is computed)}
For a word $w=w'x_b$ of length $d$, $\ip{w}{v_a(h)}=\ip{w'}{u_b}$ if $b\le a$ and $0$ otherwise. Put $\varphi_a(u)=\ip{u}{h}$. Since $E_{cb}^{\mathsf T}=E_{bc}$ changes a letter $c$ into $b$,
\[ \varphi_b(u)=\ip{u}{u_b}=-D(b)^{-1}\sum_{c=b+1}^{a}\ \sum_{q:\,u_q=c}\varphi_c(u[q:=b]), \]
where $u[q:=b]$ is $u$ with the letter at position $q$ replaced by $b$. Iterating this recursion down a tower of degrees, with the same right-append convention at every level, evaluates $\ip{w}{x}$ for every basis vector $x$ of every level.

\section{The Pieri decomposition and Theorem L}\label{sec:L}

\begin{proposition}[Pieri decomposition]\label{prop:pieri}
Let $p>d$, $\lambda\vdash d$, $\ell=\ell(\lambda)$, and let $Z\subseteq W_{d-1}\otimes\kk$ be a homogeneous polynomial submodule of degree $d-1$ for the algebraic group $GL_\ell$ over $\kk$ (equivalently, an $S(\ell,d-1)$-submodule), defined over $\Fp$: $Z=(Z_0)_\kk$ for an $\Fp$-subspace $Z_0\subseteq W_{d-1}\otimes\Fp$. Then
\[ \HW_\lambda(Z\otimes V_\kk)=\bigoplus_{a}v_a\big(\HW_{\lambda-\varepsilon_a}(Z)\big), \]
the sum over all removable corners $a$ of $\lambda$, and each $v_a$ is injective. The same identity holds over $\Fp$ with $Z_0$ in place of $Z$.
\end{proposition}
\begin{proof}
``$\supseteq$'': by Proposition~\ref{prop:hw}, $v_a(y)$ is highest weight. Its components $u_b$ are obtained from $y\in Z$ by the lowering operators $E_{cb}$, $c>b$, and scalars; these lie in $S(\ell,d-1)$ (fact (i) of Section~\ref{sec:modular}), so $u_b\in Z$ (Lemma~\ref{lem:Jmodule}(c)). Hence $v_a(y)\in Z\otimes V_\kk$.

\emph{Directness and injectivity (G3).} Suppose $\sum_a v_a(y_a)=0$ with not all $y_a$ zero, and let $a_0$ be the largest corner with $y_{a_0}\ne0$. The $x_{a_0}$-component (last letter $x_{a_0}$) of $v_a(y_a)$ is $0$ for $a<a_0$, since $v_a$ only appends letters $x_b$ with $b\le a$. For $a=a_0$ it is $u_{a_0}=y_{a_0}$. Hence $y_{a_0}=0$, a contradiction.

This argument uses neither semisimplicity nor $p>d$ beyond the invertibility of the $D(b)$.

\emph{Dimension.} By Lemma~\ref{lem:G2}(a) at degree $d-1<p$, $Z\cong\bigoplus_\nu L(\nu)^{z_\nu}$ as $S(\ell,d-1)$-modules. By fact (ii) of Section~\ref{sec:modular}, $Z\otimes V_\kk$ is an $S(\ell,d)$-module, with formal character $\mathrm{ch}(Z)\cdot(x_1+\dots+x_\ell)=\sum_\nu z_\nu\,s_\nu s_{(1)}$. By Pieri's rule $s_\nu s_{(1)}=\sum s_{\nu+\square}$ \cite[Theorem~7.15.7]{St99} (only boxes giving at most $\ell$ rows contribute in $\ell$ variables), and since an $S(\ell,d)$-module is determined by its character for $d<p$ (Lemma~\ref{lem:G2}(a)), $Z\otimes V_\kk\cong\bigoplus_\nu\bigoplus_{\square}L(\nu+\square)^{z_\nu}$. By Lemma~\ref{lem:G2}(c), $\dim\HW_\lambda(Z\otimes V_\kk)=[Z\otimes V_\kk:L(\lambda)]=\sum_a z_{\lambda-\varepsilon_a}=\sum_a\dim\HW_{\lambda-\varepsilon_a}(Z)$. This equals the dimension of the right side.

\emph{Over $\Fp$.} Both sides of the identity for $Z_0$ are $\Fp$-subspaces ($v_a$ is defined over $\Fp$), contained in one another by the first part of the proof, and they become equal after extension to $\kk$; by Lemma~\ref{lem:ext}(c) they are equal. Injectivity and directness over $\Fp$ follow from those over $\kk$.
\end{proof}

\begin{theorem}[Theorem L]\label{thm:L}
Let $p>15$ be prime, $\lambda\vdash15$, $\ell=\ell(\lambda)$, and let $a_1,\dots,a_r$ be \emph{all} removable corners of $\lambda$, with $\mu_j=\lambda-\varepsilon_{a_j}$. For each $j$, let $N_j\subseteq W_{14}\otimes\Fp$ be a space spanned by highest-weight vectors $h_{j,1},\dots,h_{j,k_j}$ of weight $\mu_j$, such that
\[ (\star)\qquad \HW_{\mu_j}(J_{14}^\perp)\subseteq N_j . \]
Put $D=\sum_jk_j$. Let $S$ be any finite set of integer relations of weight $\lambda$ (elements of the $\Z$-span of the generators), and let $B[r,(j,k)]=\ip{r}{v_{a_j}(h_{j,k})}\bmod p$ for $r\in S$. If $\rank_{\Fp}B=D$, then $m_\lambda=0$ over every field of characteristic $0$.
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:modp} it suffices to show $\ker_{\Fp}M_\lambda^{\mathrm{full}}=0$.

Let $c\in\ker_{\Fp}M^{\mathrm{full}}_\lambda$ and $h=\sum_Tc_Te_T$. Then $h\in\HW_\lambda(W_{15}\otimes\Fp)$ by Lemma~\ref{lem:poly}(a). Also $h\perp J_{15}$: its weight-$\lambda$ part by the choice of $c$, and other weight spaces are orthogonal automatically.

Since $J_{14}\otimes V\subseteq J_{15}$, $h\in(J_{14}\otimes V)^\perp=J_{14}^\perp\otimes V$. Here $Z_0=J_{14}^\perp$ is an $\Fp$-subspace whose extension $(J_{14}^\perp)_\kk$ is an $S(\ell,14)$-submodule by Lemma~\ref{lem:Jmodule}(b). By Proposition~\ref{prop:pieri} (over $\Fp$), $h=\sum_jv_{a_j}(y_j)$ with $y_j\in\HW_{\mu_j}(J_{14}^\perp)\subseteq N_j$ by $(\star)$. Write $y_j=\sum_kg_{j,k}h_{j,k}$ with $g_{j,k}\in\Fp$. For $r\in S\subseteq J_{15}$, $0=\ip{r}{h}=(Bg)_r$. Full column rank gives $g=0$, so $h=0$, and $c=0$ by Lemma~\ref{lem:poly}(c).
\end{proof}

\begin{remark}[what is and is not needed]\label{rem:L}
\begin{enumerate}[leftmargin=*]
\item \emph{One side suffices.} Only $J_{14}\otimes V\subseteq J_{15}$ is used. Left-multiplied relations $x_b\otimes r'$ may be added as rows, but are not required. The mirror theorem (prepending $x_b$, using $V\otimes J_{14}$) is equally valid. Kernels and lifts must use the same side.
\item \emph{Rows.} Any integer relations of weight $\lambda$ may serve as rows. We use $s_5(u_1,\dots,u_5)$ with all $u_i$ nonempty consecutive blocks of a word (elements of $V_5$). Right-multiplied relations $r'\otimes x_b$ ($r'\in J_{14}$) may also be used as rows, but they are not orthogonal to the test space in general. The theorem only requires $N_j\supseteq\HW_{\mu_j}(J_{14}^\perp)$, and in practice $N_j$ may be strictly larger, being cut out by finitely many sampled rows. A vector of $N_j$ outside $J_{14}^\perp$ can then pair nontrivially with some $r'\otimes x_b$. Only under the additional hypothesis $N_j=\HW_{\mu_j}(J_{14}^\perp)$ (the true surviving space) do we get $v_{a_j}(N_j)\subseteq J_{14}^\perp\otimes V=(J_{14}\otimes V)^\perp$; this uses that $(J_{14}^\perp)_\kk$ is stable under the $E_{cb}$ (Lemma~\ref{lem:Jmodule}(b),(c)). In that case right-multiplied rows vanish identically on the test space and are redundant. Nothing in the proofs depends on this remark. Our certificates use only the rows $s_5(u_1,\dots,u_5)$ described above, and the soundness of Theorem~\ref{thm:L} holds for any choice of rows. Empirically, the internal-substitution class (relations not of the form $r'x$ or $xr'$) is what forces vanishing; see \S\ref{sec:controls}.
\item \emph{Supersets.} $(\star)$ requires only a superset of the true modular null space. Sampling fewer rows at degree $14$ only enlarges $N_j$, and so can only make the test fail (rank $<D$), never succeed falsely. The soundness-critical requirement is that $N_j$ \emph{contains} $\HW_{\mu_j}(J_{14}^\perp)$; see Lemma~\ref{lem:wit}.
\item \emph{All corners.} Dropping a corner removes a summand in Proposition~\ref{prop:pieri}, and the proof breaks. Computationally this produces false zeros (\S\ref{sec:controls}).
\item \emph{Basis independence.} The $h_{j,k}$ need not be in polytabloid coordinates and need not be linearly independent (dependence forces $\rank B<D$).
\item \emph{Use of $p>15$:} semisimplicity of $S(\ell,14)$ and $S(\ell,15)$ (Lemma~\ref{lem:G2}, Proposition~\ref{prop:pieri}), and invertibility of $D(b)\le14$. All representation theory takes place over $\kk=\Fpb$ (Section~\ref{sec:modular}); the finite group $GL_\ell(\Fp)$ plays no role.
\end{enumerate}
\end{remark}

\section{The tower}\label{sec:tower}

\begin{lemma}[tower lemma]\label{lem:tower}
Let $p>d\ge2$, $\mu\vdash d$, and let $S_d$ be a finite set of integer relations of weight $\mu$. Suppose that, for every removable corner $a$ of $\mu$, $N_{\mu-\varepsilon_a}$ is spanned by highest-weight vectors of weight $\mu-\varepsilon_a$ and satisfies $(\star)$ at degree $d-1$: $\HW_{\mu-\varepsilon_a}(J_{d-1}^\perp)\subseteq N_{\mu-\varepsilon_a}$. Then
\[ N^{\mathrm{tow}}_\mu:=\Big\{x\in\textstyle\sum_a v_a(N_{\mu-\varepsilon_a}) : \ip{r}{x}=0\ \ \forall r\in S_d\Big\} \]
is spanned by highest-weight vectors of weight $\mu$ and satisfies $\HW_\mu(J_d^\perp)\subseteq N^{\mathrm{tow}}_\mu$.
\end{lemma}
\begin{proof}
$\HW_\mu(J_d^\perp)\subseteq\HW_\mu(J_{d-1}^\perp\otimes V)=\bigoplus_av_a(\HW_{\mu-\varepsilon_a}(J_{d-1}^\perp))\subseteq\sum_av_a(N_{\mu-\varepsilon_a})$, by Proposition~\ref{prop:pieri} over $\Fp$ with $Z_0=J_{d-1}^\perp$ (an $S(\ell,d-1)$-submodule after extension to $\kk$, by Lemma~\ref{lem:Jmodule}(b)). Moreover every element of $J_d^{\perp}$ (the orthogonal complement of $J_d$, not $J_d$ itself) is orthogonal to every $r\in S_d$, because $S_d\subseteq J_d$. Hence every element of $\HW_\mu(J_d^{\perp})$ lies in $\sum_av_a(N_{\mu-\varepsilon_a})$ and satisfies $\ip{r}{x}=0$ for all $r\in S_d$; that is, $\HW_\mu(J_d^{\perp})\subseteq N^{\mathrm{tow}}_\mu$. Vectors of $\sum_av_a(N_{\mu-\varepsilon_a})$ are highest weight by Proposition~\ref{prop:hw}, so the kernel consists of highest-weight vectors.
\end{proof}

\begin{corollary}[direct and hybrid levels]\label{cor:hybrid}
For any $\mu\vdash d<p$, the \emph{direct} space $N^{\mathrm{dir}}_\mu=\{x\in\spn_{\Fp}(e_T:T\in\SYT(\mu)):x\perp S_d\}$ satisfies $(\star)$ by Lemma~\ref{lem:G2}(d). Direct and tower spaces may be mixed freely within a level. Starting from direct spaces at a base degree $d_0$ and applying Lemma~\ref{lem:tower} at degrees $d_0+1,\dots,14$, every level satisfies $(\star)$. The resulting degree-$14$ spaces are valid inputs to Theorem~\ref{thm:L}, provided $p>15$.
\end{corollary}

\begin{remark}[G1]
There is \emph{no} general inclusion between $N^{\mathrm{tow}}_\mu$ and $N^{\mathrm{dir}}_\mu$: they are cut out by different sampled rows. (An earlier working note asserted $N^{\mathrm{tow}}\subseteq N^{\mathrm{dir}}$ ``always''; this is false in general and is not used.) Equality of the two spaces was \emph{observed} computationally wherever both were computed (\S\ref{sec:repro}).
\end{remark}

\section{Certified kernels: superset soundness with rank witnesses}\label{sec:soundness}

At each level, the null space is computed as the kernel of a finite matrix. Let $X$ have the basis $\xi_1,\dots,\xi_c$: polytabloids at a direct level, or lifted vectors $v_a(\text{child basis})$ at a tower level. Let $A=(\ip{r}{\xi_i})_{r\in S,i}$ over $\Fp$.

\begin{lemma}[full-kernel witness]\label{lem:wit}
Let $K\in\Fp^{c\times d}$ satisfy:
(i) $AK=0$;
(ii) some $d$ rows of $K$ form the identity matrix $I_d$;
(iii) some $(c-d)\times(c-d)$ submatrix of $A$ is nonsingular.
Then the columns of $K$ form a basis of $\ker A$, i.e.\ of $\{x\in X: x\perp S\}$ in the coordinates $\xi$.
\end{lemma}
\begin{proof}
By (ii), $\rank K=d$, so $\dim\mathrm{col}(K)=d$. By (iii), $\rank A\ge c-d$, so $\dim\ker A\le d$. By (i), $\mathrm{col}(K)\subseteq\ker A$. Thus $\mathrm{col}(K)\subseteq\ker A$, $\dim\ker A\le d$ and $\dim\mathrm{col}(K)=d$, so $\mathrm{col}(K)=\ker A$; and the $d$ columns of $K$, being independent, form a basis of it.
\end{proof}

Condition (iii) is the essential one. Without it, a buggy eliminator could output a basis of a proper subspace of the kernel. Such a basis would violate $(\star)$ and could lead to a false certificate. Checks (i)--(ii) alone cannot detect this. All three conditions are recomputed from explicit row specifications by the verifier (\S\ref{sec:certs}).

At degree $15$, a nonsingular $D_\lambda\times D_\lambda$ submatrix of $B$ proves $\rank B=D_\lambda$. Here $D_\lambda=\sum_j\dim N_{\mu_j}$ is computed from the stored child bases over \emph{all} corners.

\subsection*{What the stored data must satisfy}
The following lemma states exactly which properties of the stored data (\S\ref{sec:certs}) are used, in the form in which they are checked by a complete chain (Section~\ref{sec:levels}). Let $p>15$ be prime. For each $\mu\vdash d$, $8\le d\le14$, the stored data consist of a matrix $K_\mu\in\Fp^{c_\mu\times d_\mu}$, a kind (\emph{direct} or \emph{lift}, recorded explicitly in the stored kind field, \S\ref{sec:certs}), for lift kind a list of corners $a_1<\dots<a_r$, and a list $W_\mu$ of $c_\mu-d_\mu$ row specifications (the witness rows) together with $c_\mu-d_\mu$ column indices. Define vectors $\eta^\mu_1,\dots,\eta^\mu_{c_\mu}\in W_d\otimes\Fp$ and $\xi^\mu_k=\sum_j(K_\mu)_{jk}\,\eta^\mu_j$ recursively:
\begin{itemize}[leftmargin=*]
\item direct kind: $\eta^\mu_j=e_{T_j}$, where $T_1,T_2,\dots$ are the standard tableaux of shape $\mu$ in the stored order;
\item lift kind: with $\nu_t=\mu-\varepsilon_{a_t}$, the list $(\eta^\mu_j)_j$ is $v_{a_1}(\xi^{\nu_1}_1),\dots,v_{a_1}(\xi^{\nu_1}_{d_{\nu_1}}),v_{a_2}(\xi^{\nu_2}_1),\dots,v_{a_r}(\xi^{\nu_r}_{d_{\nu_r}})$.
\end{itemize}
Put $N_\mu=\spn(\xi^\mu_1,\dots,\xi^\mu_{d_\mu})$ and $A_\mu=(\ip{r}{\eta^\mu_j})_{r\in W_\mu,\ 1\le j\le c_\mu}$, where $r$ denotes the relation specified by a row. We call $c_\mu$ and $d_\mu$ the \emph{coordinate counts} of $\mu$; Lemma~\ref{lem:indep} below shows that under the hypotheses of Lemma~\ref{lem:suff} they are the dimensions of $X_\mu=\spn(\eta^\mu_j)$ and $N_\mu$.

\begin{lemma}[sufficiency of the stored data]\label{lem:suff}
Suppose that for every $\mu\vdash d$ with $8\le d\le14$:
\begin{enumerate}[label=(C\arabic*),start=0,leftmargin=*]
\item every $r\in W_\mu$ is a specification $s_5(u_1,\dots,u_5)$ of weight $\mu$ with five nonempty consecutive blocks of a word, so $r\in J_d$;
\item if $\mu$ has lift kind, then $d\ge9$, the stored corners are \emph{all} removable corners of $\mu$, in increasing order, and $c_\mu=\sum_td_{\nu_t}$; if $\mu$ has direct kind, then $c_\mu=f_\mu$ (every $\mu\vdash8$ has direct kind);
\item the matrix $A_\mu$ used in (C3) and (C5) is the matrix of pairings $\ip{r}{\eta^\mu_j}$ defined above; computationally, every reconstructed entry equals the pairing specified by Lemma~\ref{lem:poly}(b), Definition~\ref{def:lift} and its adjoint form, applied to the stored data;
\item $A_\mu K_\mu=0$;
\item some $d_\mu$ rows of $K_\mu$ form the identity matrix $I_{d_\mu}$;
\item the $(c_\mu-d_\mu)$-square submatrix of $A_\mu$ on the stored columns is nonsingular.
\end{enumerate}
Then for every such $\mu$, $N_\mu$ is spanned by highest-weight vectors of weight $\mu$ and $\HW_\mu(J_d^\perp)\subseteq N_\mu$, i.e.\ $(\star)$ holds. In particular, for every $\lambda\vdash15$ the vectors $h_{j,k}=\xi^{\mu_j}_k$ may be used in Theorem~\ref{thm:L}.

(Condition (C2) is part of the definition of $A_\mu$; it is listed separately because it is the one condition that a program can only meet by evaluating the entries correctly. It is item (A3) of the trusted base, Section~\ref{sec:trust}.)
\end{lemma}
\begin{proof}
Induction on $d$. Let $X_\mu=\spn(\eta^\mu_j)$, let $\eta^\mu\colon\Fp^{c_\mu}\to X_\mu$ be the map $g\mapsto\sum_jg_j\eta^\mu_j$, and $N^W_\mu=\{x\in X_\mu:\ip{r}{x}=0\ \forall r\in W_\mu\}$.
(1) $N^W_\mu=\eta^\mu(\ker A_\mu)$, since $\ip{r}{\eta^\mu(g)}=(A_\mu g)_r$; no linear independence of the $\eta^\mu_j$ is needed.
(2) By (C2), $A_\mu$ is the pairing matrix. By (C3), $\mathrm{col}(K_\mu)\subseteq\ker A_\mu$; by (C5), $\dim\ker A_\mu\le d_\mu$; by (C4), $\dim\mathrm{col}(K_\mu)=d_\mu$. Hence $\ker A_\mu=\mathrm{col}(K_\mu)$ and $N^W_\mu=\eta^\mu(\mathrm{col}K_\mu)=N_\mu$.
(3) Direct kind: by (C1) and Lemma~\ref{lem:G2}(d) (here $p>d$), $X_\mu=\HW_\mu(W_d\otimes\Fp)$. By (C0), $W_\mu\subseteq J_d$, so $\HW_\mu(J_d^\perp)\subseteq X_\mu\cap W_\mu^\perp=N^W_\mu=N_\mu$.
(4) Lift kind: the children $\nu_t$ have degree $d-1\ge8$ and satisfy $(\star)$ by induction. By (C1) the corner list is complete, and $X_\mu=\sum_tv_{a_t}(N_{\nu_t})$ by definition. Lemma~\ref{lem:tower} with $S_d=W_\mu$ gives $\HW_\mu(J_d^\perp)\subseteq N^{\mathrm{tow}}_\mu=N^W_\mu=N_\mu$.
In both cases the $\eta^\mu_j$ are highest-weight vectors of weight $\mu$ (Lemma~\ref{lem:poly}(a), Proposition~\ref{prop:hw}), hence so are the $\xi^\mu_k$.
\end{proof}

Lemma~\ref{lem:suff} does not need the stored coordinate vectors to be linearly independent. They are, however, independent, so that the coordinate counts are dimensions.

\begin{lemma}[independence of the stored coordinate vectors]\label{lem:indep}
Let $p>15$, and suppose that (C1) and (C4) hold for every $\mu\vdash d$, $8\le d\le14$. Then for every such $\mu$ the vectors $\eta^\mu_1,\dots,\eta^\mu_{c_\mu}$ are linearly independent, and so are $\xi^\mu_1,\dots,\xi^\mu_{d_\mu}$. Hence $\dim X_\mu=c_\mu$, $\dim N_\mu=d_\mu$, and, for $\lambda\vdash15$ with corners $a_j$, the vectors $v_{a_j}(\xi^{\mu_j}_k)$ are independent and span a space of dimension $D_\lambda=\sum_jd_{\mu_j}$.
\end{lemma}
\begin{proof}
Induction on $d$. \emph{Direct kind.} By (C1), $c_\mu=f_\mu$ and the $\eta^\mu_j$ are the standard polytabloids $e_{T_j}$, which are independent modulo $p$ (Lemma~\ref{lem:poly}(c)). \emph{Lift kind.} The children $\nu_t$ have degree $d-1\ge8$, so by induction the $\xi^{\nu_t}_k$, $1\le k\le d_{\nu_t}$, are independent highest-weight vectors of weight $\nu_t$ in $W_{d-1}\otimes\Fp$. Apply Proposition~\ref{prop:pieri} with $Z_0=W_{d-1}\otimes\Fp$ (whose extension is trivially an $S(\ell,d-1)$-submodule): each $v_{a_t}$ is injective on $\HW_{\nu_t}(W_{d-1}\otimes\Fp)$, so the $v_{a_t}(\xi^{\nu_t}_k)$, $k=1,\dots,d_{\nu_t}$, are independent for each $t$; and the sum $\sum_tv_{a_t}(\HW_{\nu_t}(W_{d-1}\otimes\Fp))$ is direct, so the union over $t$ is independent. By (C1) the corners $a_t$ are distinct (all removable corners, increasing), and this union is exactly the list $\eta^\mu_1,\dots,\eta^\mu_{c_\mu}$. \emph{Both kinds.} $(\xi^\mu_1,\dots,\xi^\mu_{d_\mu})=(\eta^\mu_1,\dots,\eta^\mu_{c_\mu})K_\mu$, and $K_\mu$ has full column rank $d_\mu$ by (C4); a matrix of full column rank maps an independent family to an independent family. The statement for $\lambda\vdash15$ is the lift-kind step once more.
\end{proof}

At degree $15$ the certificate for $\lambda\vdash15$ consists of the corners, the children, $D_\lambda$ and $D_\lambda$ row specifications. Let $B_\lambda=(\ip{r}{v_{a_j}(\xi^{\mu_j}_k)})_{r,(j,k)}$ be the $D_\lambda\times D_\lambda$ matrix of these rows against the lifted children vectors.

\begin{corollary}[the finite hypothesis (H)]\label{cor:main}
Let $p>15$ be prime. Hypothesis (H) consists of (C0)--(C5) for every stored $\mu\vdash d$, $8\le d\le14$, together with
\begin{enumerate}[label=(C\arabic*),start=6,leftmargin=*]
\item for every $\lambda\vdash15$: the stored corners are all removable corners of $\lambda$; the children are $\mu_j=\lambda-\varepsilon_{a_j}$ with the stored $\xi^{\mu_j}_k$; $D_\lambda=\sum_jd_{\mu_j}$; every row is a specification $s_5(u_1,\dots,u_5)$ of weight $\lambda$ with five nonempty consecutive blocks of a word; every entry of $B_\lambda$ equals the specified pairing; and $\det B_\lambda\ne0$ in $\Fp$ (vacuous if $D_\lambda=0$).
\end{enumerate}
If (H) holds, then $m_\lambda=0$ for all $\lambda\vdash15$, and $N(5)=15$.
\end{corollary}
\begin{proof}
By Lemma~\ref{lem:suff}, the $h_{j,k}=\xi^{\mu_j}_k$ satisfy $(\star)$. By (C6), all corners are present and $\rank_{\Fp}B_\lambda=D_\lambda$, where $D_\lambda$ is the number of the $h_{j,k}$; the rows are elements of $J_{15}$. Theorem~\ref{thm:L} gives $m_\lambda=0$, and Corollary~\ref{cor:goal} with Kuzmin's lower bound gives $N(5)=15$.
\end{proof}

\begin{remark}[relation to Lemmas~\ref{lem:tower} and~\ref{lem:wit}]
Lemma~\ref{lem:suff} is Lemma~\ref{lem:wit} combined with Lemma~\ref{lem:tower} and Corollary~\ref{cor:hybrid}, written for the stored data. It differs from Lemma~\ref{lem:wit} in two respects: only the witness rows are used (the other stored rows can only cut $N_\mu$ further and are irrelevant for $(\star)$), and the proof does not use linear independence of the coordinate vectors $\eta^\mu_j$ (which nevertheless holds, Lemma~\ref{lem:indep}). The ordering conventions (order of standard tableaux, corners increasing, child order) are labellings; soundness needs only that the same interpretation is used at every degree and in the degree-$15$ reconstruction. Condition (C2), and its degree-$15$ analogue in (C6), is the requirement that the entries of $A_\mu$ and of $B_\lambda$ are evaluated correctly (the same numbering is used in \cite[\texttt{K-LOW/SUFFICIENCY.md}]{ARCH}); this is item (A3) of Section~\ref{sec:trust}.
\end{remark}

\section{Algorithm, certificates and verification}\label{sec:certs}

\subsection{Algorithm (certifying pipeline)}
The certifying pipeline (``checker'' below) was run to completion at $p=65521$ and at $p=65519$.
\begin{enumerate}[leftmargin=*]
\item \emph{Rows.} A row specification is a word $w$ of weight $\mu$ and four cut points $c_1<c_2<c_3<c_4$. It denotes the integer relation $s_5(u_1,\dots,u_5)$ with $u_1=w[0{:}c_1]$, \dots, $u_5=w[c_4{:}d]$, i.e.\ the sum of the $120$ block orderings with multiplicity. Row specifications are drawn from a seeded generator (a random shuffle of the weight multiset plus four distinct cut points). Every certificate stores its rows explicitly, so the random number generator is not trusted.
\item \emph{Base degree $d_0=8$.} For each $\nu\vdash8$, compute $N^{\mathrm{dir}}_\nu$ in polytabloid coordinates ($f_\nu\le90$), with a rank witness.
\item \emph{Degrees $9$--$13$.} Tower levels: columns are $v_a(\text{child basis})$ over all corners; rows are sampled $R_d$ relations, added until the rank stalls. Every kernel has a witness as in Lemma~\ref{lem:wit}.
\item \emph{Degree $14$.} Hybrid. For the $34$ shapes with $f_\mu\le2100$, direct kernels; for the other $101$, tower kernels.
\item \emph{Degree $15$.} For each $\lambda\vdash15$, assemble $B$ from all corners and $D_\lambda+10$ sampled rows (no top-up was ever needed). Then extract a nonsingular $D_\lambda\times D_\lambda$ minor.
\end{enumerate}
The largest linear-algebra problem anywhere in this chain has a few thousand columns. No large dense elimination is involved.

\subsection{Certificate format (KLCHK-cert-1)}
There is one directory per prime. The file \texttt{deg8.npz} stores, for each $\nu\vdash 8$: the kernel matrix $K$ (columns of $\SYT(\nu)$ ordered by the base-$16$ row-word code), the row specifications, and the witness row and column indices. The files \texttt{deg9.npz}, \dots, \texttt{deg14.npz} store the same per shape, together with an explicit \emph{kind} field, which distinguishes the two kinds of Lemma~\ref{lem:suff}: the value \texttt{base} denotes direct kind (columns in polytabloid coordinates, ordered as in \texttt{deg8.npz}), and the value \texttt{lift} denotes lift kind (columns in lifted coordinates: corners increasing, then the child basis order), in which case the corner list is also stored. At degrees $9$--$13$ every shape has lift kind; at degree $14$, $34$ shapes have kind \texttt{base} and $101$ have kind \texttt{lift}. Every shape in \texttt{deg8.npz} has direct kind (that file has no kind field). The file \texttt{certs/cert\_$\lambda$.json} stores $p$, the corners, the children, the child dimensions, $D_\lambda$, $D_\lambda$ explicit row specifications, and $\det\bmod p$.

\subsection{Verification}
The verifier \texttt{verify\_certs.py} is separate from the producing process. It recomputes:
\begin{enumerate}[label=(V\arabic*),leftmargin=*]
\item every row of every stored kernel, from its explicit specification, at the requested degrees, evaluating lifted rows through the whole stored tower below;
\item for each shape: $AK=0$ exactly; the identity block in $K$; and the witness minor's determinant $\ne0$ modulo $p$, by plain numpy integer Gaussian elimination (no FFPACK);
\item that the corner list is exactly the set of removable corners, and that the number of lifted columns is $\sum$ (child coordinate counts, i.e.\ numbers of stored child columns);
\item for each $\lambda\vdash15$: all corners present; $D_\lambda=\sum$ child coordinate counts; and the $D_\lambda\times D_\lambda$ matrix of the certificate rows rebuilt, with $\det\ne0\bmod p$ by numpy elimination \emph{and} by FFPACK, equal to the stored value;
\item that $p$ is a prime $>15$, and that all $176$ partitions have certificates;
\item spot checks: random rows at every level up to degree $13$, re-evaluated by an independent pure-Python chain-form evaluator (based on the pure-Python polytabloid pairing of a third code base), required to agree with the C engine.
\end{enumerate}

\subsection{Independent evaluator and hardened verifier}
Two further programs re-check the stored chain at $p=65521$.
\begin{itemize}[leftmargin=*]
\item \emph{Independent evaluator} (\texttt{klow.c} with Python drivers, \cite[\texttt{K-LOW}]{ARCH}). It was written from the definitions of this paper (Lemma~\ref{lem:poly}(b), Definition~\ref{def:lift} and its adjoint form) by a separate agent that neither read nor called \texttt{lift.c}, \texttt{eng.py}, \texttt{kcore.py} or the verifiers; it loads only the stored data files. For every stored shape of degrees $8$--$14$ it evaluates the witness rows and checks (C0)--(C5) of Lemma~\ref{lem:suff}; every witness determinant is computed by its own numpy elimination, by big-integer Bareiss elimination for minors of size $\le120$, and by Sage (\texttt{matrix(GF(p)).det()}) for all \NklowMinors{} non-empty minors. For every $\lambda\vdash15$ it recomputes the corners and $D_\lambda$, checks the certificate rows, rebuilds $B$ and computes $\det B$ by numpy and by Bareiss elimination. It was validated against literal constructions: James polytabloids expanded as word vectors, explicit forward lifts with exact rationals, the highest-weight property, and a negative control (Section~\ref{sec:controls}); at degree $8$ all \NklowLitEight{} stored rows were also checked from literal vectors with no engine at all.
\item \emph{Audit evaluator} (\texttt{indep\_eval.py}, pure Python and numpy, \cite[\texttt{K-AUDIT}]{ARCH}). Written by the arithmetic and code audit; it imports nothing from the original pipeline, but its author had reviewed \texttt{lift.c}. It rebuilt all $176$ degree-$15$ matrices $B$ (\NieCerts/176 with nonzero determinant equal to the stored value). Its $169$ non-empty matrices are identical, entry by entry, to those of the independent evaluator (\NklowBsame/\NklowBfiles). Entry-by-entry comparison with the original C engine on all certificates: \StatCompare.
\item \emph{Hardened verifier} (\texttt{verify\_certs\_v2.py}, \cite[\texttt{K-HARD}]{ARCH}). The original verifier plus strict validation of every input (primality and range of $p$, exact key sets, integer dtypes, entry ranges, letters in $[0,\ell(\lambda))$, weights, cut points, witness indices, complete corner lists, children and child dimensions, $D_\lambda$, duplicate rows) and guards at the boundary of the C engine. Validation passed at both primes (\StatHardVal); the full run at $65521$ passed ($\NhardShapes/463$ kernels, $\NhardCerts/176$ certificates). Its corruption test suite behaved as expected in \NhardTests/\NhardTestsTot{} cases.
\end{itemize}

\subsection{Trusted computing base}\label{sec:trust}
We separate what is \emph{sufficient} for the Main Theorem from the many \emph{redundant} checks.

\subsubsection*{(A) A sufficient trusted base}
\begin{enumerate}[label=(A\arabic*),leftmargin=*]
\item \emph{Mathematics.} Sections~\ref{sec:reduction}--\ref{sec:soundness}: Lemmas~\ref{lem:lin}--\ref{lem:Md}, \ref{lem:poly}, \ref{lem:modp}, \ref{lem:Jmodule}, \ref{lem:ext}, \ref{lem:G2}, Propositions~\ref{prop:hw} and~\ref{prop:pieri}, Theorem~\ref{thm:L}, Lemma~\ref{lem:tower}, Lemma~\ref{lem:suff} and Corollary~\ref{cor:main}, including the literature inputs flagged there (characters of the simple $S(\ell,d)$-modules for $p>d$; James's standard basis theorem; Schur--Weyl duality; Pieri's rule) and Kuzmin's lower bound.
\item \emph{A validated certificate archive.} The stored kernels of degrees $8$--$14$ and the $176$ degree-$15$ certificates at $p=65521$, identified by sha256 (recorded in the logs and in the archive manifest \cite{ARCH}), read identically by every check.
\item \emph{One correct relation evaluator.} A program that computes the entries $\ip{r}{\eta^\mu_j}$ of every $A_\mu$ and the entries of every $B_\lambda$ exactly as specified by Lemma~\ref{lem:poly}(b), Definition~\ref{def:lift} and its adjoint form (conditions (C2) and the entry part of (C6)).
\item \emph{Exact verification of the witness conditions.} Exact arithmetic modulo $p$ that checks, for every stored object, the structural conditions (C0), (C1) and the structural part of (C6), and the rank conditions (C3)--(C5) and $\det B_\lambda\ne0$, on the entries produced by (A3); together with the compiler, interpreter and hardware that run it.
\end{enumerate}
Schematically:
\[ \text{(A1)}\ +\ \text{(A2)}\ +\ \text{(A3)}\ +\ \text{(A4)}\ \Longrightarrow\ \text{(H) holds (Corollary~\ref{cor:main})}\ \Longrightarrow\ m_\lambda=0\ \ \forall\lambda\vdash15\ \Longrightarrow\ N(5)=15. \]
A program realizing (A3) and (A4) on every object of (A2) is a \emph{complete chain}. Two complete chains, written independently, have been run at $p=65521$:
\begin{itemize}[leftmargin=*]
\item \emph{Chain I (\texttt{klow.c}-based).} (A3): the independent evaluator \texttt{klow.c} with its Python drivers. (A4): its own numpy modular elimination, which checked (C0)--(C5) on all \NklowShapes{} kernels and (C6) on all \NklowCerts/176 certificates. Arithmetic: residues are $<p<2^{16}$; every unreduced \texttt{uint64} accumulator is at most $8192(p-1)^2<2^{45}$, which was proved by a separate audit from the actual loops (status: \StatKlaud). The audit also found that the executed shared library is reproduced byte for byte from the audited source. An overflow-instrumented rebuild ran on a large part of the real data (all kernels of degrees $8$--$13$, $127/135$ at degree $14$, and $91/176$ degree-$15$ certificates, $2.6\cdot10^{13}$ checked operations) and on adversarial inputs, with no wrap-around; it reproduced the witness and certificate matrices bit for bit. AddressSanitizer and UndefinedBehaviorSanitizer runs were clean. The audit found eight robustness defects (for example, unchecked memory allocation), none of which can produce a wrong value without the run failing. A separate input validator covers every input assumption of this chain; it passes on the data and rejects $37/37$ deliberate corruptions.
\item \emph{Chain II (\texttt{lift.c} + verifier).} (A3): the original engine \texttt{lift.c}. (A4): the separate verifier \texttt{verify\_certs.py} with its numpy integer elimination, and its hardened version \texttt{verify\_certs\_v2.py}, whose input validation checks (C0), (C1) and the structural part of (C6). Arithmetic: a separate audit proved bounds for every unreduced accumulator (worst case $120\cdot 2^{13}(p-1)^2<2^{52}$ in \texttt{lift.c}; every \texttt{int64} path of the verifier below $2^{62}$); an overflow-instrumented build found no wrap-around, and sanitizer runs were clean (\StatKaudit).
\end{itemize}
\emph{If either of these two complete chains is correct, the conclusion $N(5)=15$ follows.} The residual risk common to both is a shared misreading of the specification by independently written code; it is addressed by the literal tests of each evaluator and by the agreement of the evaluators (all $169$ non-empty degree-$15$ matrices identical for \texttt{klow.c} and the audit evaluator\ifCompare, and for the audit evaluator and \texttt{lift.c}, so all three agree entry by entry\fi; and $488$ sampled stored rows at degrees $9$--$14$ with $0$ mismatches between \texttt{klow.c} and the audit evaluator \cite[\texttt{K-LOW/REPORT.md}]{ARCH}). Python integers are exact. Software and hardware: Python, numpy, gcc and the hardware listed in \cite[\texttt{DEPENDENCIES.md}]{ARCH}.

\subsubsection*{(B) Redundant checks}
None of the following is needed if one of the two chains above is correct; each guards against particular failures.
\begin{itemize}[leftmargin=*]
\item \texttt{lift.c} and the original verifier (redundant given Chain I), and \texttt{klow.c} (redundant given Chain II);
\item the original producer and its eliminator (its in-run checks; the random number generator is not trusted, since rows are stored explicitly);
\item FFPACK (second eliminator of Chain II), Sage/FLINT and big-integer Bareiss elimination (second and third eliminators of Chain I: \NklowMinorsOk/\NklowMinors{} witness minors of degrees $8$--$14$ by Sage, those of size $\le120$ and $\NklowBareiss$ of the $169$ non-empty degree-$15$ determinants by Bareiss);
\item the third evaluator \texttt{indep\_eval.py} of the audit (all $176$ degree-$15$ matrices);
\item the production pipelines (\S\ref{sec:repro}) and the extra primes $65519$, $32003$, $31991$;
\item the direct route for the $109$ partitions with $k\le3$, Eick's $A(2,5,F)$ and the Shestakov--Zhukavets theorem for $k\le2$;
\item the small-$n$ regressions and negative controls (\S\ref{sec:controls}).
\end{itemize}

\section{Verification categories and status}\label{sec:levels}

\subsection{Six categories}\label{sec:cats}
We use the following terms throughout. A stage is \emph{complete} in a category only if the corresponding log shows it. Otherwise it is \emph{pending}. The categories are not a linear hierarchy; what the Main Theorem needs is one complete chain (category 4 or 5), i.e.\ a check of hypothesis (H) of Corollary~\ref{cor:main} on every stored object.
\begin{enumerate}[label=(\arabic*),leftmargin=*]
\item \emph{Producer self-check.} The producing process checks its own output. For each kernel it checks $AK=0$, the identity block and a nonsingular witness minor (Lemma~\ref{lem:wit}). For each degree-$15$ test it finds a nonsingular $D_\lambda\times D_\lambda$ minor. The same code computes and checks.
\item \emph{Separate exact rank check.} The separate program \texttt{verify\_certs.py} reloads the stored kernels and certificates and regenerates every row from its explicit specification. It then recomputes (V1)--(V5) of \S\ref{sec:certs} with its own exact elimination code (numpy, and FFPACK for determinants). It shares only the row-evaluation engine \texttt{lift.c} with the producer.
\item \emph{Independent relation reconstruction.} The matrix entries $\ip{r}{\xi}$ (expansion of $s_5$, polytabloid pairing, lift recursion) are recomputed by code that shares nothing with \texttt{lift.c}, and checked or compared.
\item \emph{Complete-chain coverage.} Category (2), together with the input validation of the hardened verifier, has been carried out for \emph{every} stored object of the chain at one prime: all kernels at degrees $8$--$14$ and all $176$ certificates, with the certificates referring to exactly these files (sha256 recorded in the verifier logs). This checks (C0)--(C6), i.e.\ hypothesis (H), with \texttt{lift.c} as the evaluator: Chain II of Section~\ref{sec:trust}.
\item \emph{Independent complete-chain verification.} Category (3) has been carried out for every stored object of the chain at one prime, with checks (C0)--(C6), by an evaluator and eliminator independent of \texttt{lift.c} and of the verifiers: Chain I of Section~\ref{sec:trust}.
\item \emph{Alternative discovery reproduction.} The same statements are obtained by code with an independent kernel extractor: the production pipeline (\S\ref{sec:repro}), the direct route without Theorem~\ref{thm:L}, and an independent direct checker. A reproduction is not a certificate. The production pipeline is also a port of the same lift formula, so it guards against implementation errors but not against an error in that formula. The formula is covered by the proof of Proposition~\ref{prop:hw}, by exact tests and by the regressions.
\end{enumerate}
The Main Theorem's computational hypothesis (H) is exactly the list of checks (C0)--(C6) performed by one complete chain; categories (4) and (5) each record such a chain. At $p=65521$ both are reported: complete-chain coverage \StatCoverA, independent complete-chain verification \StatIndepA. At $p=65519$ only complete-chain coverage is reported (\StatCoverB); independent complete-chain verification was \StatIndepB.

\subsection{Status table}
Table~\ref{tab:status} is generated by \texttt{scripts/status.py} from the logs of the computation at build time (2026-12-06 22:30 EST, UTC$-$5). All jobs it covers had finished by then. Entries in categories (3) and (5) are computed from the logs of the independent evaluator (\texttt{K-LOW}) and of the audit evaluator (\texttt{K-AUDIT}, \texttt{K-REC41}).

{\footnotesize
\setlength{\tabcolsep}{2.5pt}
\begin{longtable}{Q{1.9cm}Q{1.6cm}Q{1.7cm}Q{2.6cm}Q{1.3cm}Q{2.0cm}Q{2.4cm}}
\caption{Verification status by stage and category. ``Stage'' rows A--F belong to the certifying pipeline, G is the production pipeline and H the direct route ($k\le3$). Fractions count shapes (degrees $\le14$) or partitions (degree $15$).}\label{tab:status}\\
\toprule
stage & (1) producer self-check & (2) separate exact rank check & (3) indep.\ relation reconstruction & (4) complete-chain coverage & (5) indep.\ complete-chain verification & (6) alternative discovery reproduction\\
\midrule\endfirsthead
\toprule
stage & (1) & (2) & (3) & (4) & (5) & (6)\\
\midrule\endhead
A: $p{=}65521$, deg $8$--$13$ & \stAself & \stArank & \stArecon & \stAcover & \stAindep & \stAalt\\
B: $p{=}65521$, deg $14$ & \stBself & \stBrank & \stBrecon & \stBcover & \stBindep & \stBalt\\
C: $p{=}65521$, deg $15$ & \stCself & \stCrank & \stCrecon & \stCcover & \stCindep & \stCalt\\
\midrule
D: $p{=}65519$, deg $8$--$13$ & \stDself & \stDrank & \stDrecon & \stDcover & \stDindep & \stDalt\\
E: $p{=}65519$, deg $14$ & \stEself & \stErank & \stErecon & \stEcover & \stEindep & \stEalt\\
F: $p{=}65519$, deg $15$ & \stFself & \stFrank & \stFrecon & \stFcover & \stFindep & \stFalt\\
\midrule
G: production $32003/31991$ & \stGself & \stGrank & \stGrecon & \stGcover & \stGindep & \stGalt\\
H: direct route, $k\le3$ & \stHself & \stHrank & \stHrecon & \stHcover & \stHindep & \stHalt\\
\bottomrule
\end{longtable}
}

\noindent\emph{Notes.} At $65519$ the final verifier pass re-checked degrees $13$ and $14$ in full, after an earlier run had stopped partway through degree~$13$. It was then stopped by its memory cap during the certificate checks, so the remaining certificates were re-checked one per process (logs \texttt{verify\_p65519\_certs\_fq\_*}). The counts in Table~\ref{tab:status} are the union of these logs. Complete-chain coverage at $65519$ combines these verifier runs with the hardened verifier's input validation at that prime (\StatHardVal).

\subsection{Dependency chains and the case $D_\lambda=0$}\label{sec:D0}
Every degree-$15$ certificate depends on the whole chain below it. Suppose a stored kernel at some degree $d\le14$ were too small, i.e.\ violated $(\star)$. Then every space lifted from it would be too small as well, and a later full-rank test could succeed falsely. Checking the degree-$15$ determinants (stage C, category (2)) does not detect this; only a complete chain, i.e.\ category (4) or (5), does. This matters most for the seven partitions with $D_\lambda=0$:
\[ (15),\ (14,1),\ (13,2),\ (13,1^2),\ (12,3),\ (12,2,1),\ (12,1^3). \]
For these the degree-$15$ certificate is vacuous: $B$ has no columns, and the stored ``determinant'' is that of the empty matrix. The conclusion $m_\lambda=0$ rests entirely on the zero null spaces of their degree-$14$ children $(14)$, $(13,1)$, $(12,2)$, $(12,1^2)$, $(11,3)$, $(11,2,1)$, $(11,1^3)$. At $p=65521$ these are direct kernels of dimension $0$ (with $f_\mu=1,13,77,78,273,560,286$). The only witness for each is a nonsingular $f_\mu\times f_\mu$ minor of the sampled degree-$14$ relation matrix. For these seven $\lambda$, the status of the Theorem~L argument is therefore exactly the status of stage~B: separate exact rank check \StatAfourteen, and independent relation reconstruction \StatKlow{} (each of the seven witness minors was re-evaluated by the independent evaluator and its determinant recomputed by two further eliminators). All seven have hook class $k\le3$, so they are independently confirmed by the direct route (stage~H). Those with $k\le2$ are also covered by the Shestakov--Zhukavets theorem \cite[Theorem~3.1]{SZ04}.

\subsection{Dimension reduction}\label{sec:dimred}
The largest direct test is for the staircase $\lambda=(5,4,3,2,1)$, with $f_\lambda=292{,}864$ columns. Theorem~\ref{thm:L} replaces it by the matrix $B$ with
\[ D_{(5,4,3,2,1)}=19+27+28+27+19=120 \]
columns. These are the null-space dimensions of the five children $(4,4,3,2,1)$, $(5,3,3,2,1)$, $(5,4,2,2,1)$, $(5,4,3,1,1)$ and $(5,4,3,2)$, which are lifted (tower) kernels at degree $14$. The certificate stores $120$ explicit rows. Its determinant modulo $65521$ is nonzero, and the same children dimensions occur at $65519$. Over all $\lambda\vdash15$, $\sum_\lambda D_\lambda=5351$, against $\sum_\lambda f_\lambda=10{,}349{,}536$, and $42$ partitions have $f_\lambda>10^5$. The price is the chain below degree $15$. Its largest kernel computations at $65521$ have $2079$ columns and at most $3150$ sampled rows (a direct degree-$14$ kernel). The largest degree-$13$ null space has dimension $145$, and the largest degree-$14$ null space has dimension $33$. These figures were read from the stored kernel files \cite[\texttt{data/p65521}]{ARCH}.

Two different reductions should be kept apart. (a) The \emph{largest final rank-test dimension} drops from $f_{(5,4,3,2,1)}=292{,}864$ to $D_{(5,4,3,2,1)}=120$, a factor of about $2{,}440$. (b) The \emph{aggregate} final test size drops from $\sum_\lambda f_\lambda=10{,}349{,}536$ to $\sum_\lambda D_\lambda=5{,}351$, a factor of about $1{,}934$. Neither is a claim about running time or memory, which are dominated by the chain below degree $15$. Table~\ref{tab:cost} lists the measured costs recorded in the logs; entries marked ``not recorded'' were not logged.

{\footnotesize
\begin{longtable}{Q{5.2cm}Q{9.2cm}}
\caption{Measured costs (from the logs and archive reports; no estimates).}\label{tab:cost}\\
\toprule
item & value (source)\\
\midrule
Certificate generation, $p=65521$ (certifying pipeline) & wall time about $3$\,h\,$38$\,min for the certifying session reported in the source (later reruns and the run at $65519$ not included), at most $4$ concurrent single-threaded processes; peak RSS about $20$\,GB per process on a first degree-$13$ attempt, afterwards at most about $8$\,GB per process; CPU-hours not recorded \cite[\texttt{K-LCHK/CHECK-REPORT.md}, \S6]{ARCH}\\
Independent complete-chain verification (Chain I), original run & about $3.3$ core-hours on one core, peak memory $11.9$\,GB \cite[\texttt{K-LOW/REPORT.md}]{ARCH}\\
Chain I, clean-room rerun & $3{,}433$\,s wall on $8$ cores \cite[\texttt{REPRODUCTION.md}]{ARCH}\\
Hardened verifier (Chain II), full run at $65521$, clean room & $477$\,s wall \cite[\texttt{REPRODUCTION.md}]{ARCH}\\
Witness rows evaluated at degrees $8$--$14$ (Chain I) & \NklowRows\\
Entries of the $169$ non-empty degree-$15$ matrices $B_\lambda$ & $309{,}211$ $(=\sum_\lambda D_\lambda^2)$\\
Archive & $1{,}058$ files in the manifest \cite[\texttt{REPRODUCTION.md}]{ARCH}; total size not recorded in the logs\\
Hardware and software & AMD Ryzen Threadripper 3960X (24 cores); Python 3.12.16, numpy 2.5.5, gcc 16.2.0, SageMath 10.10 \cite[\texttt{DEPENDENCIES.md}]{ARCH}; installed memory not recorded\\
\bottomrule
\end{longtable}
}

\section{Results}\label{sec:results}
Each item is tagged with the verification category it has reached (Section~\ref{sec:levels}).

\subsection{Certifying run at $p=65521$}
\begin{itemize}[leftmargin=*]
\item Degrees $8$--$13$: all $328$ shapes passed categories (1) and (2) ((V1)--(V3), $0$ failures). \NspotA{} spot checks by an independent pure-Python evaluator (category (3)) found $0$ mismatches.
\item Degree $14$: all $135$ shapes ($101$ lifted, $34$ direct) passed category (1): $AK=0$, identity block, nonzero witness determinant. We have $\sum_{\mu\vdash14}d_\mu=1249$ and $\max d_\mu=33$. Category (2): \StatAfourteen{} (\NverAfourteen/135 in the logs at build time).
\item Degree $15$: all $176$ partitions $\lambda\vdash15$ give $\rank B=D_\lambda$, so all pass category (1). All $176$ certificates pass category (2) ((V4)--(V5)), with determinants from two engines agreeing with the stored values. $D_\lambda$ ranges over $[0,120]$, with $\sum_\lambda D_\lambda=5351$. Seven $\lambda$ have $D_\lambda=0$ (\S\ref{sec:D0}).
\item Complete-chain coverage (category (4), Chain II) at $65521$: \StatCoverA. Hardened verifier, full run: \StatHard{} (\NhardShapes/463 kernels, \NhardCerts/176 certificates).
\item Independent complete-chain verification (category (5), Chain I) at $65521$: \StatIndepA. The independent evaluator checked (C0)--(C5) of Lemma~\ref{lem:suff} on all \NklowShapes{} shapes of degrees $8$--$14$ (\NklowRows{} witness rows evaluated), $0$ failures; \NklowMinorsOk/\NklowMinors{} non-empty witness minors with nonzero determinant confirmed by Sage; all \NklowCerts/176 degree-$15$ certificates checked against (C6) and rebuilt ($7$ with $D_\lambda=0$; for the other $169$, $\det B\neq0$ equal to the stored value by two eliminators). Audit evaluator: \NieCerts/176 certificates rebuilt, matrices identical to the independent evaluator's (\NklowBsame/\NklowBfiles).
\end{itemize}

\subsection{Second prime $p=65519$}
At build time (2026-12-06 22:30 EST, UTC$-$5), \NcertB{} of the $176$ degree-$15$ certificates at $p=65519$ had been written (category (1)). All have full rank, with the same $D_\lambda$ as at $65521$. The degree-$13$ and degree-$14$ null-space dimensions agree with $p=65521$ for all $236$ shapes. Category (2): \NverBlow/328 shapes of degrees $8$--$13$ are verified, degree $14$ is \StatBfourteen{} (\NverBfourteen/135), and \NcertokB/176 certificates are verified. With the hardened verifier's input validation, which passed at $65519$, this gives complete-chain coverage (category (4)) at $65519$: \StatCoverB. Independent relation reconstruction and independent complete-chain verification (categories (3) and (5)) were not performed at this prime.

\subsection{Full table}
Table~\ref{tab:all} lists all $176$ partitions. Columns:
\begin{itemize}[leftmargin=*]
\item $f_\lambda$; the hook class $k$;
\item the children null-space dimensions $d_{\lambda-\varepsilon_a}$ (corners in increasing row order) at $p=65521$, and their sum $D_\lambda$;
\item ``65521'': V = certificate verified;
\item ``65519'': V = certificate verified, F = full-rank certificate written but not verified, pend.\ = not computed;
\item ``prod'': $D_\lambda$ in the production pipeline at $p=32003/31991$, with full rank at both primes and two row seeds each;
\item ``dch'': production Theorem-L test with \emph{direct} degree-$14$ children (F = full rank, -- = not run);
\item ``direct'': direct full-rank computations at degree $15$ (P = first production code, R = certificate-emitting rerun, C = independent checker code; the digit is the number of primes, each $>15$).
\end{itemize}

{\footnotesize
\setlength{\tabcolsep}{3pt}
\begin{longtable}{lrrlrcccc l}
\caption{All $\lambda\vdash15$.}\label{tab:all}\\
\toprule
$\lambda$ & $f_\lambda$ & $k$ & children $d_\mu$ & $D_\lambda$ & 65521 & 65519 & prod & dch & direct\\
\midrule\endfirsthead
\toprule
$\lambda$ & $f_\lambda$ & $k$ & children $d_\mu$ & $D_\lambda$ & 65521 & 65519 & prod & dch & direct\\
\midrule\endhead
$(15)$ & 1 & 1 & 0 & 0 & V & V & 0/0 & -- & C2 P2 \\
$(14,1)$ & 14 & 2 & 0+0 & 0 & V & V & 0/0 & -- & C2 P2 \\
$(13,2)$ & 90 & 2 & 0+0 & 0 & V & V & 0/0 & -- & C2 P2 \\
$(13,1^{2})$ & 91 & 2 & 0+0 & 0 & V & V & 0/0 & -- & C2 P2 \\
$(12,3)$ & 350 & 2 & 0+0 & 0 & V & V & 0/0 & F & C2 P2 \\
$(12,2,1)$ & 715 & 3 & 0+0+0 & 0 & V & V & 0/0 & F & C2 P2 \\
$(12,1^{3})$ & 364 & 2 & 0+0 & 0 & V & V & 0/0 & F & C2 P2 \\
$(11,4)$ & 910 & 2 & 1+0 & 1 & V & V & 1/1 & F & C2 P2 \\
$(11,3,1)$ & 2835 & 3 & 3+0+0 & 3 & V & V & 3/3 & F & C2 P2 \\
$(11,2^{2})$ & 1925 & 3 & 2+0 & 2 & V & V & 2/2 & F & C2 P2 \\
$(11,2,1^{2})$ & 2925 & 3 & 3+0+0 & 3 & V & V & 3/3 & F & C2 P2 \\
$(11,1^{4})$ & 1001 & 2 & 1+0 & 1 & V & V & 1/1 & F & C2 P2 \\
$(10,5)$ & 1638 & 2 & 2+1 & 3 & V & V & 3/3 & F & C2 P2 \\
$(10,4,1)$ & 7007 & 3 & 5+3+1 & 9 & V & V & 9/9 & F & C2 P2 \\
$(10,3,2)$ & 9100 & 3 & 7+2+3 & 12 & V & V & 12/12 & F & C2 P2 \\
$(10,3,1^{2})$ & 11088 & 3 & 7+3+3 & 13 & V & V & 13/13 & F & C2 P2 \\
$(10,2^{2},1)$ & 9450 & 3 & 6+3+2 & 11 & V & V & 11/11 & F & C2 P2 \\
$(10,2,1^{3})$ & 7722 & 3 & 5+1+3 & 9 & V & V & 9/9 & F & C2 P2 \\
$(10,1^{5})$ & 2002 & 2 & 3+1 & 4 & V & V & 4/4 & F & C2 P2 \\
$(9,6)$ & 2002 & 2 & 1+2 & 3 & V & V & 3/3 & F & C2 P2 \\
$(9,5,1)$ & 11375 & 3 & 5+5+2 & 12 & V & V & 12/12 & F & C2 P2 \\
$(9,4,2)$ & 22113 & 3 & 9+7+5 & 21 & V & V & 21/21 & F & C1 P1 \\
$(9,4,1^{2})$ & 25025 & 3 & 9+7+5 & 21 & V & V & 21/21 & F & C1 P1 \\
$(9,3^{2})$ & 12740 & 3 & 4+7 & 11 & V & V & 11/11 & F & C2 P2 \\
$(9,3,2,1)$ & 42042 & 4 & 16+6+7+7 & 36 & V & V & 36/36 & F & -- \\
$(9,3,1^{3})$ & 26950 & 3 & 11+5+7 & 23 & V & V & 23/23 & F & C1 P1 \\
$(9,2^{3})$ & 13650 & 3 & 6+6 & 12 & V & V & 12/12 & F & C2 P2 \\
$(9,2^{2},1^{2})$ & 24948 & 3 & 11+5+6 & 22 & V & V & 22/22 & F & C1 P1 \\
$(9,2,1^{4})$ & 14300 & 3 & 6+3+5 & 14 & V & V & 14/14 & F & C2 P2 \\
$(9,1^{6})$ & 3003 & 2 & 2+3 & 5 & V & V & 5/5 & F & C2 P2 \\
$(8,7)$ & 1430 & 2 & 1+1 & 2 & V & V & 2/2 & F & C2 P2 \\
$(8,6,1)$ & 11583 & 3 & 3+5+1 & 9 & V & V & 9/9 & F & C2 P2 \\
$(8,5,2)$ & 32032 & 3 & 6+9+5 & 20 & V & V & 20/20 & F & P1 \\
$(8,5,1^{2})$ & 35100 & 3 & 8+9+5 & 22 & V & V & 22/22 & F & P1 \\
$(8,4,3)$ & 35035 & 3 & 9+4+9 & 22 & V & V & 22/22 & F & P1 \\
$(8,4,2,1)$ & 91000 & 4 & 21+16+9+9 & 55 & V & V & 55/55 & F & -- \\
$(8,4,1^{3})$ & 53625 & 3 & 14+11+9 & 34 & V & V & 34/34 & F & R2 \\
$(8,3^{2},1)$ & 57330 & 4 & 15+16+4 & 35 & V & V & 35/35 & F & -- \\
$(8,3,2^{2})$ & 58968 & 4 & 15+6+16 & 37 & V & V & 37/37 & F & -- \\
$(8,3,2,1^{2})$ & 100100 & 4 & 27+11+11+16 & 65 & V & V & 65/65 & F & -- \\
$(8,3,1^{4})$ & 44550 & 3 & 14+6+11 & 31 & V & V & 31/31 & F & R2 \\
$(8,2^{3},1)$ & 42042 & 3 & 12+11+6 & 29 & V & V & 29/29 & F & R2 \\
$(8,2^{2},1^{3})$ & 43120 & 3 & 13+6+11 & 30 & V & V & 30/30 & F & R2 \\
$(8,2,1^{5})$ & 19305 & 3 & 8+2+6 & 16 & V & V & 16/16 & F & C1 P1 \\
$(8,1^{7})$ & 3432 & 2 & 2+2 & 4 & V & V & 4/4 & F & C2 P2 \\
$(7^{2},1)$ & 5005 & 3 & 3+1 & 4 & V & V & 4/4 & F & C2 P2 \\
$(7,6,2)$ & 25025 & 3 & 3+6+3 & 12 & V & V & 12/12 & F & C1 P1 \\
$(7,6,1^{2})$ & 27027 & 3 & 3+8+3 & 14 & V & V & 14/14 & F & C1 P1 \\
$(7,5,3)$ & 45045 & 3 & 7+9+6 & 22 & V & V & 22/22 & F & R2 \\
$(7,5,2,1)$ & 108108 & 4 & 16+21+8+6 & 51 & V & V & 51/51 & F & -- \\
$(7,5,1^{3})$ & 61425 & 3 & 9+14+8 & 31 & V & V & 31/31 & F & R2 \\
$(7,4^{2})$ & 25025 & 3 & 3+9 & 12 & V & V & 12/12 & F & C1 P1 \\
$(7,4,3,1)$ & 135135 & 4 & 22+15+21+9 & 67 & V & V & 67/67 & F & -- \\
$(7,4,2^{2})$ & 112112 & 4 & 19+15+21 & 55 & V & V & 55/55 & F & -- \\
$(7,4,2,1^{2})$ & 184275 & 4 & 33+27+14+21 & 95 & V & V & 95/95 & -- & -- \\
$(7,4,1^{4})$ & 75075 & 3 & 16+14+14 & 44 & V & V & 44/44 & F & R1 \\
$(7,3^{2},2)$ & 90090 & 4 & 15+15+15 & 45 & V & V & 45/45 & F & -- \\
$(7,3^{2},1^{2})$ & 122850 & 4 & 23+27+15 & 65 & V & V & 65/65 & F & -- \\
$(7,3,2^{2},1)$ & 159250 & 4 & 30+12+27+15 & 84 & V & V & 84/84 & F & -- \\
$(7,3,2,1^{3})$ & 150150 & 4 & 32+13+14+27 & 86 & V & V & 86/86 & F & -- \\
$(7,3,1^{5})$ & 51975 & 3 & 13+8+14 & 35 & V & V & 35/35 & F & R2 \\
$(7,2^{4})$ & 34398 & 3 & 6+12 & 18 & V & V & 18/18 & F & P1 \\
$(7,2^{3},1^{2})$ & 70070 & 3 & 16+13+12 & 41 & V & V & 41/41 & F & R2 \\
$(7,2^{2},1^{4})$ & 51975 & 3 & 14+8+13 & 35 & V & V & 35/35 & F & R2 \\
$(7,2,1^{6})$ & 19305 & 3 & 6+2+8 & 16 & V & V & 16/16 & F & C1 P1 \\
$(7,1^{8})$ & 3003 & 2 & 3+2 & 5 & V & V & 5/5 & F & C2 P2 \\
$(6^{2},3)$ & 21450 & 3 & 7+3 & 10 & V & V & 10/10 & F & C1 P1 \\
$(6^{2},2,1)$ & 50050 & 4 & 16+3+3 & 22 & V & V & 22/22 & F & -- \\
$(6^{2},1^{3})$ & 28028 & 3 & 9+3 & 12 & V & V & 12/12 & F & C1 P1 \\
$(6,5,4)$ & 30030 & 3 & 3+3+7 & 13 & V & V & 13/13 & F & C1 P1 \\
$(6,5,3,1)$ & 128700 & 4 & 10+22+16+7 & 55 & V & V & 55/55 & F & -- \\
$(6,5,2^{2})$ & 100100 & 4 & 9+19+16 & 44 & V & V & 44/44 & F & -- \\
$(6,5,2,1^{2})$ & 162162 & 4 & 16+33+9+16 & 74 & V & V & 74/74 & -- & -- \\
$(6,5,1^{4})$ & 63700 & 3 & 6+16+9 & 31 & V & V & 31/31 & F & R2 \\
$(6,4^{2},1)$ & 80080 & 4 & 9+22+3 & 34 & V & V & 34/34 & F & -- \\
$(6,4,3,2)$ & 175175 & 4 & 19+15+19+22 & 75 & V & V & 75/75 & F & -- \\
$(6,4,3,1^{2})$ & 231660 & 4 & 27+23+33+22 & 105 & V & V & 105/105 & -- & -- \\
$(6,4,2^{2},1)$ & 243243 & 4 & 28+30+33+19 & 110 & V & V & 110/110 & -- & -- \\
$(6,4,2,1^{3})$ & 221130 & 4 & 30+32+16+33 & 111 & V & V & 111/111 & -- & -- \\
$(6,4,1^{5})$ & 70070 & 3 & 12+13+16 & 41 & V & V & 41/41 & F & R1 \\
$(6,3^{3})$ & 50050 & 4 & 6+15 & 21 & V & V & 21/21 & F & -- \\
$(6,3^{2},2,1)$ & 210210 & 4 & 27+30+23+15 & 95 & V & V & 95/95 & F & -- \\
$(6,3^{2},1^{3})$ & 156000 & 4 & 23+32+23 & 78 & V & V & 78/78 & F & -- \\
$(6,3,2^{3})$ & 112112 & 4 & 16+6+30 & 52 & V & V & 52/52 & F & -- \\
$(6,3,2^{2},1^{2})$ & 221130 & 4 & 33+16+32+30 & 111 & V & V & 111/111 & -- & -- \\
$(6,3,2,1^{4})$ & 150150 & 4 & 27+14+13+32 & 86 & V & V & 86/86 & F & -- \\
$(6,3,1^{6})$ & 43120 & 3 & 11+6+13 & 30 & V & V & 30/30 & F & R2 \\
$(6,2^{4},1)$ & 63700 & 3 & 9+16+6 & 31 & V & V & 31/31 & F & R2 \\
$(6,2^{3},1^{3})$ & 75075 & 3 & 14+14+16 & 44 & V & V & 44/44 & F & R1 \\
$(6,2^{2},1^{5})$ & 44550 & 3 & 11+6+14 & 31 & V & V & 31/31 & F & R2 \\
$(6,2,1^{7})$ & 14300 & 3 & 5+3+6 & 14 & V & V & 14/14 & F & C2 P2 \\
$(6,1^{9})$ & 2002 & 2 & 1+3 & 4 & V & V & 4/4 & F & C2 P2 \\
$(5^{3})$ & 6006 & 3 & 3 & 3 & V & V & 3/3 & F & C2 P2 \\
$(5^{2},4,1)$ & 54054 & 4 & 9+10+3 & 22 & V & V & 22/22 & F & -- \\
$(5^{2},3,2)$ & 96525 & 4 & 19+9+10 & 38 & V & V & 38/38 & F & -- \\
$(5^{2},3,1^{2})$ & 126126 & 4 & 27+16+10 & 53 & V & V & 53/53 & F & -- \\
$(5^{2},2^{2},1)$ & 125125 & 4 & 28+16+9 & 53 & V & V & 53/53 & F & -- \\
$(5^{2},2,1^{3})$ & 112112 & 4 & 30+6+16 & 52 & V & V & 52/52 & F & -- \\
$(5^{2},1^{5})$ & 34398 & 3 & 12+6 & 18 & V & V & 18/18 & F & P1 \\
$(5,4^{2},2)$ & 81081 & 4 & 4+19+9 & 32 & V & V & 32/32 & F & -- \\
$(5,4^{2},1^{2})$ & 100100 & 4 & 6+27+9 & 42 & V & V & 42/42 & F & -- \\
$(5,4,3^{2})$ & 75075 & 4 & 4+6+19 & 29 & V & V & 29/29 & F & -- \\
$(5,4,3,2,1)$ & 292864 & 5 & 19+27+28+27+19 & 120 & V & V & 120/120 & F & -- \\
$(5,4,3,1^{3})$ & 210210 & 4 & 15+23+30+27 & 95 & V & V & 95/95 & F & -- \\
$(5,4,2^{3})$ & 125125 & 4 & 9+16+28 & 53 & V & V & 53/53 & F & -- \\
$(5,4,2^{2},1^{2})$ & 243243 & 4 & 19+33+30+28 & 110 & V & V & 110/110 & -- & -- \\
$(5,4,2,1^{4})$ & 159250 & 4 & 15+27+12+30 & 84 & V & V & 84/84 & F & -- \\
$(5,4,1^{6})$ & 42042 & 3 & 6+11+12 & 29 & V & V & 29/29 & F & R2 \\
$(5,3^{3},1)$ & 100100 & 4 & 9+27+6 & 42 & V & V & 42/42 & F & -- \\
$(5,3^{2},2^{2})$ & 126126 & 4 & 10+16+27 & 53 & V & V & 53/53 & F & -- \\
$(5,3^{2},2,1^{2})$ & 231660 & 4 & 22+33+23+27 & 105 & V & V & 105/105 & -- & -- \\
$(5,3^{2},1^{4})$ & 122850 & 4 & 15+27+23 & 65 & V & V & 65/65 & F & -- \\
$(5,3,2^{3},1)$ & 162162 & 4 & 16+9+33+16 & 74 & V & V & 74/74 & -- & -- \\
$(5,3,2^{2},1^{3})$ & 184275 & 4 & 21+14+27+33 & 95 & V & V & 95/95 & -- & -- \\
$(5,3,2,1^{5})$ & 100100 & 4 & 16+11+11+27 & 65 & V & V & 65/65 & F & -- \\
$(5,3,1^{7})$ & 24948 & 3 & 6+5+11 & 22 & V & V & 22/22 & F & C1 P1 \\
$(5,2^{5})$ & 28028 & 3 & 3+9 & 12 & V & V & 12/12 & F & C1 P1 \\
$(5,2^{4},1^{2})$ & 61425 & 3 & 8+14+9 & 31 & V & V & 31/31 & F & R2 \\
$(5,2^{3},1^{4})$ & 53625 & 3 & 9+11+14 & 34 & V & V & 34/34 & F & R2 \\
$(5,2^{2},1^{6})$ & 26950 & 3 & 7+5+11 & 23 & V & V & 23/23 & F & C1 P1 \\
$(5,2,1^{8})$ & 7722 & 3 & 4+1+5 & 10 & V & V & 10/10 & F & C2 P2 \\
$(5,1^{10})$ & 1001 & 2 & 2+1 & 3 & V & V & 3/3 & F & C2 P2 \\
$(4^{3},3)$ & 24024 & 4 & 4+4 & 8 & V & V & 8/8 & F & -- \\
$(4^{3},2,1)$ & 75075 & 4 & 19+6+4 & 29 & V & V & 29/29 & F & -- \\
$(4^{3},1^{3})$ & 50050 & 4 & 15+6 & 21 & V & V & 21/21 & F & -- \\
$(4^{2},3^{2},1)$ & 81081 & 4 & 9+19+4 & 32 & V & V & 32/32 & F & -- \\
$(4^{2},3,2^{2})$ & 96525 & 4 & 10+9+19 & 38 & V & V & 38/38 & F & -- \\
$(4^{2},3,2,1^{2})$ & 175175 & 4 & 22+19+15+19 & 75 & V & V & 75/75 & F & -- \\
$(4^{2},3,1^{4})$ & 90090 & 4 & 15+15+15 & 45 & V & V & 45/45 & F & -- \\
$(4^{2},2^{3},1)$ & 100100 & 4 & 16+19+9 & 44 & V & V & 44/44 & F & -- \\
$(4^{2},2^{2},1^{3})$ & 112112 & 4 & 21+15+19 & 55 & V & V & 55/55 & F & -- \\
$(4^{2},2,1^{5})$ & 58968 & 4 & 16+6+15 & 37 & V & V & 37/37 & F & -- \\
$(4^{2},1^{7})$ & 13650 & 3 & 6+6 & 12 & V & V & 12/12 & F & C2 P2 \\
$(4,3^{3},2)$ & 54054 & 4 & 3+10+9 & 22 & V & V & 22/22 & F & -- \\
$(4,3^{3},1^{2})$ & 80080 & 4 & 3+22+9 & 34 & V & V & 34/34 & F & -- \\
$(4,3^{2},2^{2},1)$ & 128700 & 4 & 7+16+22+10 & 55 & V & V & 55/55 & F & -- \\
$(4,3^{2},2,1^{3})$ & 135135 & 4 & 9+21+15+22 & 67 & V & V & 67/67 & F & -- \\
$(4,3^{2},1^{5})$ & 57330 & 4 & 4+16+15 & 35 & V & V & 35/35 & F & -- \\
$(4,3,2^{4})$ & 50050 & 4 & 3+3+16 & 22 & V & V & 22/22 & F & -- \\
$(4,3,2^{3},1^{2})$ & 108108 & 4 & 6+8+21+16 & 51 & V & V & 51/51 & F & -- \\
$(4,3,2^{2},1^{4})$ & 91000 & 4 & 8+9+16+21 & 54 & V & V & 54/54 & F & -- \\
$(4,3,2,1^{6})$ & 42042 & 4 & 6+7+6+16 & 35 & V & V & 35/35 & F & -- \\
$(4,3,1^{8})$ & 9450 & 3 & 2+4+6 & 12 & V & V & 12/12 & F & C2 P2 \\
$(4,2^{5},1)$ & 27027 & 3 & 2+8+3 & 13 & V & V & 13/13 & F & C1 P1 \\
$(4,2^{4},1^{3})$ & 35100 & 3 & 3+9+8 & 20 & V & V & 20/20 & F & P1 \\
$(4,2^{3},1^{5})$ & 25025 & 3 & 3+7+9 & 19 & V & V & 19/19 & F & C1 P1 \\
$(4,2^{2},1^{7})$ & 11088 & 3 & 3+4+7 & 14 & V & V & 14/14 & F & C2 P2 \\
$(4,2,1^{9})$ & 2925 & 3 & 1+2+4 & 7 & V & V & 7/7 & F & C2 P2 \\
$(4,1^{11})$ & 364 & 2 & 1+2 & 3 & V & V & 3/3 & F & C2 P2 \\
$(3^{5})$ & 6006 & 3 & 3 & 3 & V & V & 3/3 & F & C2 P2 \\
$(3^{4},2,1)$ & 30030 & 3 & 7+3+3 & 13 & V & V & 13/13 & F & C1 P1 \\
$(3^{4},1^{3})$ & 25025 & 3 & 9+3 & 12 & V & V & 12/12 & F & C1 P1 \\
$(3^{3},2^{3})$ & 21450 & 3 & 3+7 & 10 & V & V & 10/10 & F & C1 P1 \\
$(3^{3},2^{2},1^{2})$ & 45045 & 3 & 6+9+7 & 22 & V & V & 22/22 & F & R2 \\
$(3^{3},2,1^{4})$ & 35035 & 3 & 8+4+9 & 21 & V & V & 21/21 & F & P1 \\
$(3^{3},1^{6})$ & 12740 & 3 & 6+4 & 10 & V & V & 10/10 & F & C2 P2 \\
$(3^{2},2^{4},1)$ & 25025 & 3 & 2+6+3 & 11 & V & V & 11/11 & F & C1 P1 \\
$(3^{2},2^{3},1^{3})$ & 32032 & 3 & 3+8+6 & 17 & V & V & 17/17 & F & P1 \\
$(3^{2},2^{2},1^{5})$ & 22113 & 3 & 3+6+8 & 17 & V & V & 17/17 & F & C1 P1 \\
$(3^{2},2,1^{7})$ & 9100 & 3 & 3+2+6 & 11 & V & V & 11/11 & F & C2 P2 \\
$(3^{2},1^{9})$ & 1925 & 3 & 1+2 & 3 & V & V & 3/3 & F & C2 P2 \\
$(3,2^{6})$ & 5005 & 3 & 1+2 & 3 & V & V & 3/3 & F & C2 P2 \\
$(3,2^{5},1^{2})$ & 11583 & 3 & 0+3+2 & 5 & V & V & 5/5 & F & C2 P2 \\
$(3,2^{4},1^{4})$ & 11375 & 3 & 1+3+3 & 7 & V & V & 7/7 & F & C2 P2 \\
$(3,2^{3},1^{6})$ & 7007 & 3 & 1+3+3 & 7 & V & V & 7/7 & F & C2 P2 \\
$(3,2^{2},1^{8})$ & 2835 & 3 & 1+1+3 & 5 & V & V & 5/5 & F & C2 P2 \\
$(3,2,1^{10})$ & 715 & 3 & 1+1+1 & 3 & V & V & 3/3 & F & C2 P2 \\
$(3,1^{12})$ & 91 & 2 & 0+1 & 1 & V & V & 1/1 & -- & C2 P2 \\
$(2^{7},1)$ & 1430 & 2 & 0+1 & 1 & V & V & 1/1 & F & C2 P2 \\
$(2^{6},1^{3})$ & 2002 & 2 & 1+0 & 1 & V & V & 1/1 & F & C2 P2 \\
$(2^{5},1^{5})$ & 1638 & 2 & 1+1 & 2 & V & V & 2/2 & F & C2 P2 \\
$(2^{4},1^{7})$ & 910 & 2 & 1+1 & 2 & V & V & 2/2 & F & C2 P2 \\
$(2^{3},1^{9})$ & 350 & 2 & 1+1 & 2 & V & V & 2/2 & F & C2 P2 \\
$(2^{2},1^{11})$ & 90 & 2 & 0+1 & 1 & V & V & 1/1 & -- & C2 P2 \\
$(2,1^{13})$ & 14 & 2 & 1+0 & 1 & V & V & 0/0 & -- & C2 P2 \\
$(1^{15})$ & 1 & 1 & 1 & 1 & V & V & 0/0 & -- & C2 P2 \\
\bottomrule
\end{longtable}
}

The two $D_\lambda$ differences between the checker and production, $(2,1^{13})$ and $(1^{15})$, have checker $D=1$ against production $0$. Both come from the child $(1^{14})$. In the checker it is a direct level with undersampled rows and has a sound $1$-dimensional superset kernel (Remark~\ref{rem:L}(3)). Both $\lambda$ are still full rank.

\section{Independent reproductions}\label{sec:repro}

\subsection{Production pipeline (Theorem L, primes $32003$ and $31991$)}
This is a separate C implementation. Its kernel extractor is a modified dense blocked RREF, and the lift is an independent port.
\begin{itemize}[leftmargin=*]
\item Base degree $13$: direct kernels for all $101$ $\nu\vdash13$ at both primes (independent seeds), with kernel coordinate counts identical at the two primes.
\item Tower lift $13\to14$ for all $135$ $\mu\vdash14$, with coordinate counts $d_\mu$ identical at both primes.
\item Theorem~\ref{thm:L} at degree $15$: all $176$ $\lambda$ full rank at both primes, with two row seeds each. The coordinate count $D_\lambda$ is identical at the two primes, $\sum D_\lambda=5349$, and it agrees with the checker on $174/176$ $\lambda$ (differences explained above). (No rank witness is stored for the production kernels, so Lemma~\ref{lem:indep} does not apply to them; we therefore speak of coordinate counts, not dimensions.)
\item Second route: Theorem~\ref{thm:L} with \emph{direct} degree-$14$ children, for the $\lambda$ whose children have been computed directly. So far $\NdirChildren$ $\lambda$, all full rank with the same $D_\lambda$.
\end{itemize}
The production kernels carry self-checks (re-streaming all generated rows against $K$). Their rank witness, however, comes from the same eliminator. In the sense of Lemma~\ref{lem:wit}(iii) the production run is therefore a reproduction, not a certificate.

\subsection{Comparison with Eick's $A(2,5,F)$}
For a relatively free algebra on $2$ generators, the dimension in degree $d$ is $\sum_{\lambda=(a,b)\vdash d} m_\lambda\,(a-b+1)$, the sum over partitions with at most two rows. Eick's weight vector of $A(2,5,F)$ in characteristic $0$ \cite[\S4.6]{Ei11} is $(2,4,8,16,26,44,70,104,140,168,172,137,76,21)$, and degree $15$ is zero. The checker's tower dimensions $d_\lambda$ (Section~\ref{sec:results}) give, in degrees $8$ to $14$, the values $104,140,168,172,137,76,21$ at both $p=65521$ and $p=65519$, and Theorem~\ref{thm:L} gives $0$ in degree $15$. This agreement with an independent published computation by a different method shows that the tower spaces for two-row shapes are exact, not merely containing, in these degrees.

\subsection{Degree-$14$ consistency}
\begin{itemize}[leftmargin=*]
\item The production tower coordinate counts equal the $47$ directly computed degree-$14$ deficits (two primes) of the first production run, and the tower spaces equal the directly computed kernels (span comparison) for all compared $\mu$ (at least $57$).
\item The checker's $d_\mu$ equal the production tower's on $134/135$ $\mu$. The exception is $(1^{14})$, discussed above.
\item The checker's $d_\mu$ equal all $47$ first-production direct deficits and all $58$ direct deficits of the independent direct checker.
\end{itemize}
These nonzero degree-$14$ values are upper bounds for the true $m_\mu$, and they are consistent with Kuzmin's lower bound.

\subsection{Direct route for the $109$ partitions with $k\le3$}
By Lemma~\ref{lem:modp}, a full-rank sampled matrix $M_\lambda$ modulo any prime certifies $m_\lambda=0$ directly, without Theorem~\ref{thm:L}. All $109$ partitions with $k(\lambda)\le3$ (up to $f_\lambda=75{,}075$) reached full rank in direct computations:
\begin{itemize}[leftmargin=*]
\item the first production code: $89$ $\lambda$;
\item a certificate-emitting rerun: the remaining $20$, at $p=32003$, $16$ of them also at $31991$, with pivot-row certificate files;
\item an independent checker with disjoint code (Python/Cython with FFPACK): $\NKCHK$ of the $89$, at $p=65521$, and also at $65519$ for all $\lambda$ with $f_\lambda\le15{,}015$.
\end{itemize}
Altogether, $\NtwoPrimes$ of the $109$ were confirmed at two or more primes. No degree-$15$ rank deficiency occurred in any direct run. The pivot-row certificates of the rerun have been independently re-checked only on four small cases. This route is an independent \emph{confirmation} for $k\le3$, and the Main Theorem does not depend on it.

\subsection{Small-$n$ regressions}
Both pipelines reproduce the known values with the full chain (direct base, tower, Theorem L):
\begin{itemize}[leftmargin=*]
\item $n=3$ ($N(3)=6$): all $11$ $\lambda\vdash6$ zero, and the nonzero degree-$5$ deficits reproduced;
\item $n=4$ ($N(4)=10$, \cite{VL93}): all $42$ $\lambda\vdash10$ zero, and all $23$ nonzero $\lambda\vdash9$ reproduced with identical null spaces.
\end{itemize}
The checker matched tower against direct at $26/26$ shapes ($n=3$) and $132/132$ ($n=4$, $p=65521$). At $p=65519$ one direct-side undersampling at $(1^{10})$ was resolved with $5000$ rows. At $n=5$, degrees $8$--$11$, $150$ shapes were compared with direct computations. The two sampled-direct mismatches, $(2,1^7)$ and $(3,1^8)$, were resolved by $20000$-row direct runs that equal the tower.

\section{Negative controls}\label{sec:controls}

Several principal soundness-critical ingredients were deliberately perturbed. Counts are numbers of $\lambda$ with a wrong verdict: FZ = false zero, FNZ = false nonzero.

\begin{center}\small
\begin{tabular}{lcccc}
\toprule
variant & $n{=}4,d{=}9$ & $n{=}4,d{=}10$ & $n{=}3,d{=}5$ & $n{=}3,d{=}6$\\
 & (30 $\lambda$, 23 $\ne0$) & (42 $\lambda$) & (7 $\lambda$, 3 $\ne0$) & (11 $\lambda$)\\
\midrule
baseline & 0 & 0 & 0 & 0\\
no lowering terms & 23 FZ & 0 & 3 FZ & 0\\
drop last corner & 22 FZ & 0 & 3 FZ & 0\\
right-multiplied rows only & 27 FNZ & 36 FNZ & 6 FNZ & 7 FNZ\\
left-multiplied rows only & 19 FNZ & 16 FNZ & 4 FNZ & 2 FNZ\\
corrupted $s_n$ (one ordering dropped) & 23 FZ & 0 & 3 FZ & 0\\
$D-3$ rows & 23 FNZ & 17 FNZ & -- & --\\
\bottomrule
\end{tabular}
\end{center}

These are the certifying pipeline's counts. Here $n$ is the nil exponent of the regression, so the relation corrupted is $s_n$ ($s_4$ or $s_3$), with its first ordering omitted (mode~1 of the certifying engine \texttt{lift.c}). For $n=4$ ($d=9,10$) and $n=3$, $d=6$, the production pipeline and an earlier independent prototype obtained identical counts for the lowering-term, right-only and left-only variants.

At $n=5$, degree $15$ (production, tower children):
\begin{itemize}[leftmargin=*]
\item right-multiplied rows only give rank $0$ in every tested case. This is what Remark~\ref{rem:L}(2) predicts when the children spaces equal the true surviving spaces; it is an observation, not a consequence of the construction;
\item left-multiplied rows only (no internal substitutions) give a false nonzero on $29/54$ tested certified $\lambda$ and on $7/8$ tested others.
\end{itemize}
Five tampered certificate copies were all rejected by the verifier: changed determinant, duplicated row, dropped corner, changed kernel entry, dropped kernel column. The hardened verifier was run on corrupted copies of the real $p=65521$ data and of an $n=4$ tower (letters out of range, wrong weights, bad cut points, non-partitions, wrong corners, children or child dimensions, $D_\lambda$ mismatches, duplicate rows, out-of-range or non-integer entries, wrong witness indices, missing or extra files, malformed JSON, non-prime or mismatched $p$, a changed determinant, and the five legacy tamper cases); it behaved as expected in \NhardTests/\NhardTestsTot{} cases \cite[\texttt{K-HARD/TESTS.md}]{ARCH}. For the independent evaluator, a lift computed with every denominator $D(b)$ replaced by $D(b)+1$ fails to be highest weight in \NklowCtrl{} test cases, as it must. The comparison of $v_a$ with \texttt{PieriMaps} (\S\ref{sec:intro}, $46$ cases) is a further external control of the lift formula.

\emph{Caveat.} False-zero adversaries (missing lowering terms, a dropped corner, a corrupted relation) cannot be seen at the critical degree, where every answer is zero. They are detected by the regressions one degree below ($m\ne0$), and by the $n=5$ comparisons with direct deficits at degrees $8$--$14$.

\section{Limitations and open items}\label{sec:limitations}

\begin{enumerate}[leftmargin=*]
\item \emph{Computer-assisted, not formalised.} The Main Theorem rests on the sufficient trusted base (A1)--(A4) of Section~\ref{sec:trust}, realized by either of two complete chains. It has not been formally verified, and no human expert has reviewed the mathematics or the code.
\item \emph{Evaluators.} The sufficient trusted base contains one correct relation evaluator (A3). The independent evaluator \texttt{klow.c} was written from the same paper as the original engine, so a shared misreading of the specification is the residual risk; it is addressed by literal tests, not by an independent specification. The arithmetic bounds of \texttt{klow.c} have been audited separately (\StatKlaud); the instrumented confirmation run covered only part of the data at the time of writing, and the analytic bounds are the main result.
\item \emph{Second prime.} At $65519$ the chain passed categories (1), (2) and (4) with the original engine; categories (3) and (5) were not performed there. Mathematically one prime suffices (Lemma~\ref{lem:modp}).
\item \emph{C engine versus audit evaluator, entry by entry, on all certificates:} \StatCompare. (This comparison belongs to the redundant checks (B); it shows that the three evaluators agree at degree $15$, not at degrees $8$--$14$, where agreement rests on Chain II with \texttt{lift.c} and Chain I with \texttt{klow.c} separately.)
\item \emph{Direct route.} The pivot-row certificates of the certificate-emitting rerun have been independently re-checked only on four small cases (stage H(ii)).
\item \emph{Literature inputs} (A1). The status of every citation is recorded in the bibliography; theorem numbers that we could not verify are marked as such. Kuzmin's paper \cite{Ku75}, Olver's report \cite{Ol82}, the full text of \cite{VL98} and the manuscript accompanying \cite{Sch26} were not seen.
\item \emph{Novelty.} The novelty statements are qualified by a literature search of 6 December 2026 in which some databases were unavailable; unpublished or concurrent work cannot be excluded.
\item \emph{Characteristic.} The Main Theorem concerns fields of characteristic $0$. No statement in positive characteristic is claimed; the primes $p$ above serve only as tools for certifying ranks over $\Q$ (Lemma~\ref{lem:modp}).
\item \emph{Review.} The reviews so far are by AI systems: an adversarial review of the Theorem~L argument (before draft v1, text only), and an external review of draft v1 without code or data, addressed in v2; and an adversarial review of draft v3 by an AI system, addressed in this version. No independent human expert has reviewed this work.
\end{enumerate}

\section*{Statement on AI assistance}
The computations, the code (producer, verifiers, independent evaluators), the literature searches and the drafting of this manuscript were carried out by AI agents (Anthropic Claude models) working under the direction of the author, who set the goals, the verification standards and the constraints, and decided what was run and reported. Independence claims in this paper refer to separate AI agents with restricted access to each other's code, not to separate human teams. External AI systems were used as referees. No human expert has yet checked the mathematics or the code. All responsibility for errors lies with the author.

\end{document}